\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs}
\microtypesetup{expansion=false}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
  urlcolor=urlgreen,bookmarksnumbered=true,bookmarksdepth=2,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]

\numberwithin{equation}{section}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\Zp}{\mathbb Z_p}

\allowdisplaybreaks[1]
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher}
\makeatletter
\let\setresearchauthors\@setauthors
\renewcommand{\@setauthors}{\setresearchauthors
  \par\nobreak\vskip-2pt\centerline{\normalfont\small\itshape Research Manuscript}\nobreak\vskip1pt}
\makeatother
\date{December 27, 2026}
\title[Shifted factorial periods]{Sun's Conjecture 23 via quartic transfer and logarithms of torsion values}
\newcommand{\prf}[1]{\hfill\hyperref[#1]{\textnormal{Proof}}}
\hypersetup{pdftitle={Sun's Conjecture 23 via quartic transfer and logarithms of torsion values},
pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c},
pdfsubject={Quartic supercongruences at all positive multipliers},
pdfkeywords={supercongruences, complex multiplication, Frobenius, formal groups}}
\begin{document}
\begin{abstract}
We give a uniform proof of the three quartic congruences in Sun's Conjecture 23, including the sum of base $-82944$. A comparison of the digit operator with geometric Frobenius reduces every positive multiplier to one finite-field identity per prime. We reconstruct the shifted coefficients of a symmetric cubic period and evaluate a rational derivative of an Eisenstein series by weighted logarithms of torsion values. For the new base the logarithm is governed by a genus character of discriminant $-52$. At supersingular primes a projective coordinate recovers a regularized value from a formal group of height two. We compute the first nonconstant term of the Weil pairing from an infinitesimal divisor. Discriminant $-20$ and the Gaussian lattice of conductor two give the two companion evaluations.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}
In \cite[Conjecture 23, (2.24)--(2.26)]{sun} Z.-W. Sun asks for the first residue of three quotients involving a multinomial coefficient and a cubic power. The two companion formulas for bases $648$ and $-1024$ are treated respectively in \cite[Theorem G]{facpub} and \cite[Corollary C]{multipub}. Here we treat the base $-82944$ and give a common argument for all three formulas. The problem is to preserve the full denominator when the multiplier or the multinomial coefficient is highly divisible by $p$. We first prove an exact division in a ring of restricted series. We then obtain the first digit from a rational derivative of an Eisenstein series. At a supersingular point this second step requires an explicit correction for the pole. Theorem~\ref{all23} gives the three answers in the original normalization.

\subsection*{Conventions}
For a prime $p$ write $\Fp=\mathbb Z/p\mathbb Z$, let $\mathbb Q_p$ be the field of $p$-adic numbers with $v_p(p)=1$ and $v_p(0)=+\infty$, and write $\Zp$ for its ring of integers. We set $|x|_p=p^{-v_p(x)}$. A congruence between rational numbers modulo $p^j$ means that their difference belongs to $p^j\Zp$. For a rational $p$-adic unit $a$ write
\[
 q_p(a)=\frac{a^{p-1}-1}{p}\bmod p,\qquad
 \epsilon=(-1)^{(p-1)/2}\quad(p\text{ odd}).
\]
We use $(\frac ap)$ for the Legendre symbol and $[X^i]$ for coefficient extraction. Write $\mu_n$ for the group scheme of $n$th roots of unity. The Teichm\"uller representative of a nonzero residue in $\Fp$ is the unique lift in $\Zp^\times$ satisfying $x^{p-1}=1$. Factorials with argument zero and empty products have value one. Define $E_j$ by $\operatorname{sech}t=\sum_{j\ge0}E_jt^j/j!$. For nonnegative integers $n$, put $\binom{4n}{n,n,n,n}=(4n)!/(n!)^4$.

Let $p\ge5$ be prime, $\alpha\in\Fp$, $\theta=z\,d/dz$, and
\begin{align*}
 h&=\alpha(1-\alpha),\quad H(Y)=(Y+\alpha)(Y+1/2)(Y+1-\alpha),\\
 U(Y,z)&=\sum_{k=0}^{p-1}z^k\prod_{i=0}^{k-1}\frac{H(Y+i)}{(1+Y+i)^3}
   =\sum_{j\ge0}u_j(z)Y^j.
\end{align*}
For $d\in\Fp$ write $r_j=[Y^j](\theta+Y+d)U$. The linear operator $I$ kills the constant coefficient of polynomials of degree less than $p$ and takes $z^k$ to $z^k/k$ otherwise. Apply all operators before evaluating at a point.
\subsection*{Main results}
\begin{introtheorem}\label{A}
At any $z\in\Fp\setminus\{0,1\}$ satisfying $r_0=0$, one has $r_1^2=1$. Set $Q=r_2/r_1$. For every $j\ge3$,
\[
 \frac{r_j}{r_1}=(-1)^{j-3}
 \left(QI^{j-2}u_0-I^{j-2}u_1+(j-2)I^{j-1}u_0\right).
\]
In particular $r_{j+p(p-1)}=r_j$ for $j\ge3$.
\prf{pair}
\end{introtheorem}
For the application put $\alpha=1/4$, $b=-82944$, $z=256/b$, $d=23/260$ and $p\ge17$. Use the same $H,z,d$ in characteristic zero by their rational formulas. Write
\[
 g_n=\frac{(4n)!}{n!^4 b^n},\quad S_b(n)=\sum_{0\le k<n}(260k+23)g_k,
 \quad W(n)=\frac{S_b(pn)-\epsilon p S_b(n)}{p^3n^3g_n},
\]
where $n\ge1$ in the quotient and $g_0=1$, $S_b(0)=0$. Write $\Zp\langle X\rangle$ for the ring of power series with coefficients in $\Zp$ tending to zero. For $c\in1+p\Zp$ put $c^X=\exp(X\log c)$ with the usual convergent series. We first isolate the interpolation property
\begin{equation}\label{hyp}
 W(n)=W_*(n)\quad(n\ge1),\qquad W_*\in\Zp\langle X\rangle .
\end{equation}
We derive consequences of \eqref{hyp} before proving it in Theorem~\ref{E}. This separates the prime-field calculation and finite polynomial tests from the geometric comparison.

\begin{introtheorem}[Under \eqref{hyp}]\label{B}
For each $1\le m\le p-4$ the reduction of $W_*$ modulo $p^m$ has degree at most $m-1$. With $Q=q_p(b)$ and $\mu=-10p^{-1}\sum_{i=1}^{p-1}i^{-2}\bmod p$, we have $r_0=0$, $r_1=\epsilon$, $r_2=\epsilon Q$ and
\begin{align*}
 W_*(X)&\equiv W(1)+p\,c(X-1)\pmod{p^2},\\
 (z-1)c&=260\left(r_4-Qr_3+\epsilon(Q^3/3+\mu)\right)
                    \quad\text{in }\Fp .
\end{align*}
The two coefficients on the right are given by Theorem~\ref{A} using only terms with $k\le(p-1)/2$.
\prf{digit}
\end{introtheorem}
The reductions at precision $p^m$ are determined by $W(1),\ldots,W(m)$ by interpolation at points with pairwise unit differences. The full target in Sun (2.26) is $W(n)\equiv5bE_{p-3}/72\bmod p$ for all $n\ge1$. Since the first reduction is constant, this becomes
\[
 W(1)\equiv5b E_{p-3}/72\bmod p .
\]

For $p\ge5$ keep $g_n,S_b,W$ by their factorial formulas even when $260$ is a nonunit. Write
\[
 C_p(n)=3v_p(n)+v_p((4n)!)-4v_p(n!),\qquad z=256/b.
\]
\begin{introtheorem}[Finite precision without \eqref{hyp}]\label{C}
For every prime $5\le p\le3000$ there is an explicit integral restricted series $V_p$ with
\begin{align*}
 S_b(pn)-\epsilon p S_b(n)&\equiv p^3 n^3 g_n V_p(n)\pmod{p^{32}}
                       &&(n\ge1),\\
 V_p(X)&\equiv 5b E_{p-3}/72\pmod p .
\end{align*}
Thus Sun's formula (2.26) holds whenever $C_p(n)\le28$.
The series can be chosen to satisfy
\[
 v_p(V_p(x)-V_p(y))=1+v_p(x-y)
\]
for all distinct $x,y\in\Zp$ at every prime in this interval except $617$.
At $617$ there are $s\in\Zp$ and a bijective isometry $u$ of $\Zp$ with
\[
 V_p(x)=V_p(s)+225p^2 u(x)^2,\qquad u(s)=0 .
\]
These describe the approximating series. For the original values $W(n)$ they apply modulo $p^{29-C_p(n)}$ when this precision is positive.
\prf{finite23}
\end{introtheorem}

For $p\ge17$ lift $\alpha,z,d$ by the indicated rational values, so the product defining $U$ is used over $\mathbb Q_p$ as well. Put
\[
 R(Y)=(\theta+Y+d)U(Y,z),\quad
 \Phi(n)=\frac{(4pn)!\,(n!)^4}{((pn)!)^4(4n)!}\quad(n\ge0).
\]
We use the unique restricted interpolation $\Phi(X)$ constructed in \S\ref{digit}. Define the block difference
\[
 B(X)=260\,\Phi(X)(b^{1-p})^X R(pX)-\epsilon p(260X+23).
\]
Its value at an integer $a\ge0$ is the difference between the corresponding length-$p$ block and the scaled term at $a$, divided by $g_a$. The following assertion uses no assumption on $W$.

\begin{introtheorem}[Exact obstruction]\label{D}
For any prime $p\ge17$ the series $B(X)$ is uniquely the sum of
$zH(X)J(X+1)-X^3J(X)$ and a polynomial of degree at most two, with $J$ integral restricted. Condition \eqref{hyp} is equivalent to vanishing of this polynomial. The series $J$ is coefficientwise divisible by $p^3$.
\prf{obs23}
\end{introtheorem}

\begin{introtheorem}[Exact transfer]\label{E}
For every $p\ge5$, \eqref{hyp} holds and $W_*(X)\equiv W(1)\bmod p$ coefficientwise. In particular the remainder of Theorem~\ref{D} vanishes. For $p\ge17$, Sun's (2.26) for every $n$ is equivalent to the single identity \eqref{test}. For $5\le p\le10^6$, (2.26) holds for every $n\ge1$, without any bound on $C_p(n)$.
\prf{exact23}
\end{introtheorem}
Since $g_1=24/b$ and $S_b(1)=23$, for any fixed prime the target for all $n$ now reduces to
\[
 S_b(p)\equiv23\epsilon p+\frac53p^3E_{p-3}\pmod{p^4}.
\]
Indeed the coefficient of $p^3$ is $(24/b)(5b/72)=5/3$.

The comparison argument follows \cite[Lemma 3.2 and (6.2)]{multipub}. This public preprint does not list the present parameter among its applications. We give the quartic proof including the change of lift, supply the additional endomorphism and certify the two branch calculations here. Theorem~\ref{C} and the finite-precision assertion below can also be read independently of this comparison.

\begin{introcorollary}[Five blocks and the exact local map]\label{F}
For $17\le p\le100000$ the first assertion of Theorem~\ref{C} holds with $32$ replaced by $5$, giving (2.26) for $C_p(n)\le1$ by direct polynomial calculations. At $617,27109$ one may use precision $12$ and $C_p(n)\le8$.

For every $5\le p\le100000$ except $617,27109$ the exact function $(W_*(X)-W_*(0))/p$ is a bijective isometry of $\Zp$. At the two exceptions there are $s\in\Zp$ and a bijective isometry $u$ with $u(s)=0$ and
\[
 W_*(x)=W_*(s)+p^2 a u(x)^2,\qquad
 (p,a)=(617,225),\ (27109,4744).
\]
\prf{five23}
\end{introcorollary}

There is also a differential form of the remaining test. For $j\ge1$ write $\sigma_k(j)=\sum_{d\mid j}d^k$ for the divisor power sum. With $q$ formal let
\[
 v=64q\prod_{n\ge1}(1+q^n)^{24},\quad
 T=\frac{1-v}{1+v},\quad z=1-T^2,\quad
 \Theta=q\frac{d}{dq},\qquad
 E=\frac{4E_4(q^2)-E_4(q)}3,
\]
where $E_4(q)=1+240\sum_{n\ge1}\sigma_3(n)q^n$. Here $z$ varies. Put $A=Iu_0$, $D_1=Iu_1-I^2u_0$ and $h_1=u_1/u_0$.

\begin{introtheorem}[An Eisenstein series for the prime test]\label{G}
For $\alpha=1/4$ and $p\ge17$ one has in $\Fp[[q]]$
\begin{equation}\label{modular}
 \frac{h_1A-D_1-h_1^2/2}{T^p}
   =\Theta^{p-3} E
   =80\sum_{n\ge1}n\sigma_{p-4}(n)(q^{2n}-q^n).
\end{equation}
In particular the middle series is the expansion of a rational function $\mathcal R_p(T)$ over $\Fp$. At $T_0^2=325/324$ the identity \eqref{test} is equivalent to
\begin{equation}\label{evaluation}
 \left.\left(T^p\mathcal R_p(T)
       +\frac{(A-h_1)^2-(A-Q)^2}{2}\right)\right|_{T=T_0}
     =\frac{200}{9}\epsilon E_{p-3}.
\end{equation}
One simplifies the rational function before evaluating. The correction is zero at $T_0$ if $u_0(1-T_0^2)\ne0$.
\prf{mod23}
\end{introtheorem}
Formula \eqref{reg23} below removes the shifted coefficients and Fermat quotient from this evaluation, including when $u_0$ vanishes. The formal Fourier expansion alone does not define the value at a CM point in characteristic $p$. To pass to that point we use an algebraic invariant of ordinary elliptic curves and a separate calculation at height two.

At each of the three pairs
\[
 (z_0,d)=(32/81,1/7),\quad(-1/4,3/20),\quad(-1/324,23/260)
\]
put $b=256/z_0$ using the displayed rational lift and $Q=q_p(b)$. In this notation
\[
 \mathcal J_p(z_0,d)
    =Q A(z_0)-D_1(z_0)-Q^2/2 .
\]
The weight $d$ identifies the differential line at the chosen point. It occurs explicitly in the alternative Laurent coefficient description \eqref{reg23}. The polynomial expression here is well-defined also when $u_0(z_0)=0$.

\begin{introtheorem}[Ordinary evaluation]\label{H}
For $p\ge17$ with $\left(\frac{-13}p\right)=1$,
\begin{equation}\label{newidentity}
 9\mathcal J_p(-1/324,23/260)
     =25\mathcal J_p(-1/4,3/20)=200\epsilon E_{p-3}.
\end{equation}
Here the arguments denote the two specializations in \S\ref{mod23}. Thus \eqref{evaluation} and Sun's (2.26) hold at every such prime.
\prf{ordinary}
\end{introtheorem}

\begin{introtheorem}[Supersingular evaluation and Sun 23]\label{I}
Equation \eqref{newidentity} also holds at every prime $p\ge17$ with $\left(\frac{-13}p\right)=-1$. Consequently for every prime $p\ge5$ and every positive integer $n$ one has

\[
 \frac{S_b(pn)-\epsilon p S_b(n)}{p^3n^3 g_n}
   \equiv\frac{5b}{72}E_{p-3}\pmod p,\qquad b=-82944 .
\]
Together with the results on $648$ and $-1024$ cited above this gives Sun's Conjecture 23.
\prf{inert}
\end{introtheorem}
The two evaluations for the new base are independent of the upper bounds on primes in the computational results. The next theorem also recovers the companion formulas by the same method without assuming their earlier proofs.

\begin{introtheorem}[All three quartic sums]\label{all23}
Take $(b,A',C',c')$ from the following table and define
\[
 S_b(n)=\sum_{0\le k<n}(A'k+C')\frac{(4k)!}{k!^4 b^k}.
 \qquad
 \begin{array}{r|rr|c}
 b&A'&C'&c'\\\hline
 648&7&1&-5/72\\
 -1024&20&3&1/8\\
 -82944&260&23&5/72
 \end{array}
\]
For every prime $p\ge5$ and every integer $n\ge1$,
\[
 \frac{b^{n-1}\big(S_b(pn)-\epsilon p S_b(n)\big)}
      {(pn)^3\binom{4n}{n,n,n,n}}
   \equiv c'E_{p-3}\pmod p .
\]
In particular the quotient is $p$-integral without a bound on the valuations of $n$ and the multinomial coefficient.
\prf{companion23}
\end{introtheorem}

\section{Proof strategy and dependencies}
\begin{center}
\begin{tikzpicture}[>=Stealth,b/.style={draw,rounded corners,align=center,font=\small,inner sep=4pt},g/.style={b,thick,fill=black!6},e/.style={b,dashed,draw=citeblue}]
\node[b] (a) at (0,0){Two shifts};
\node[g] (b) at (0,-1.25){Theorem \ref{A}};
\node[e] (c) at (5,0){Lemma \ref{quartcompare} and CM data};
\node[g] (d) at (5,-1.25){Theorem \ref{E}, transfer \eqref{hyp}};
\node[g] (f) at (0,-2.5){Theorem \ref{B} under \eqref{hyp}};
\node[b] (h) at (0,-3.75){Prime test \eqref{test}};
\node[g] (j) at (10,-1.25){Theorem \ref{D}};
\node[g] (m) at (0,-5){Theorem \ref{G}};
\node[g] (n) at (5,-3.75){Corollary \ref{F}};
\node[g] (i) at (10,-2.5){Theorem \ref{C}};
\node[b] (w) at (10,0){Factorial blocks};
\foreach \x/\y in {a/b,b/f,f/h,h/m,c/d,d/f,d/n,w/j,j/d,j/i,i/n}\draw[->] (\x)--(\y);
\node[b] (x) at (5,-5) {Genus character};
\node[b] (y) at (10,-5) {Tate expansion};
\node[b] (z) at (5,-6.25) {Torsion identity};
\node[b] (zz) at (10,-6.25) {Height-two jet};
\node[g] (A) at (0,-7.5) {Theorem \ref{H}};
\node[g] (B) at (5,-7.5) {Theorem \ref{I}};
\node[g] (C) at (10,-7.5) {Theorem \ref{all23}};
\foreach \x/\y in {x/z,y/z,m/A,m/z,z/A,z/B,zz/B,B/C}\draw[->] (\x)--(\y);

\draw[->] (A)--(B);
\end{tikzpicture}

\small The blue box uses direct image and uniqueness of intertwiners. Grey boxes indicate main results. The transfer part of Theorem~\ref{E} precedes its application to the prime test.
\end{center}

\section{Two shifts over the prime field}\label{pair}
\begin{proof}[Proof of Theorem~\ref{A}]
We use a two-variable extension of the differential pairing in \cite[(F5)]{pm}. Put $P=1-z$, $S=1-z^p$, $V(Y)=(U,(\theta+Y)U,(\theta+Y)^2U)^t$, and $V_i=[Y^i]V(Y)$. Use the symmetric pairing
\[
 M=\begin{pmatrix}-hz&-z/2&P\\-z/2&-P&0\\P&0&0\end{pmatrix},
 \qquad G_{ij}=V_i^tM V_j .
\]
The complete product of the $p$ ratios defining $U$ is one in $\Fp(Y)$ since every translated product is $Y^p-Y$. Thus the terms at zero and at the omitted upper endpoint give
\[
 ((\theta+Y)^3-zH(\theta+Y))U=Y^3 S.
\]
Applying $\theta+Y+Z$ to $V(Y)^t M V(Z)$ gives
$S(Y^3 U(Z,z)+Z^3 U(Y,z))$. Indeed the mixed derivatives cancel, and the coefficients of pure third, second, first and zeroth order in each operator are $P,-3z/2,-(h+1/2)z,-hz/2$. Consequently
\[
 \theta G_{ij}=S(\mathbf1_{i=3}u_j+\mathbf1_{j=3}u_i)
                 -G_{i-1,j}-G_{i,j-1}
\]
with negative indices zero.

Let $\pi$ project onto degrees divisible by $p$. Then $\pi\theta=0$, $\pi u_j=\mathbf1_{j=0}$ and $\pi(Sf)=S\pi f$. Applying $\pi$ to the equation at $(0,j+1)$ gives $\pi G_{0j}=S\mathbf1_{j=2}$. On every diagonal $i+j\ne2$ the projected values alternate in sign by the equation at $(i,j+1)$ for $i>0$, so they all vanish. On diagonal two the values are $S,-S,S$. Since the kernel of $\theta$ consists precisely of the projected polynomials, induction on the first three diagonals now gives
\[
 G_{00}=G_{01}=0,\qquad G_{02}=-G_{11}=S,\qquad G_{12}=G_{22}=0.
\]
For the last two equalities use the recurrences at $(1,2),(2,2)$ in that order. For $j\ge3$, the first two rows are
\begin{align*}
 G_{0j}/S&=(-1)^{j-3}I^{j-2}u_0,\\
 G_{1j}/S&=(-1)^{j-3}\big(I^{j-2}u_1-(j-2)I^{j-1}u_0\big).
\end{align*}
Indeed the initial derivatives at $j=3$ are $S(u_0-1)$ and $S(u_1-Iu_0)$. Thereafter differentiate the formulas using $\theta I f=f-f(0)$ and the recurrence. The zero projections fix every integration constant.

At the chosen point $S=P\ne0$ so $V_0,V_1,V_2$ are a basis by their Gram matrix. The row $\lambda=(d,1,0)$ kills $V_0$, hence
\[
 \lambda=(r_2 V_0^tM-r_1 V_1^t M)/S,\qquad
 -1/P=\lambda M^{-1}\lambda^t=-r_1^2/S .
\]
Applying this row to $V_j$ proves the formula. The exponents of $I$ on positive degrees can be reduced modulo $p-1$, and the scalar $j-2$ modulo $p$. This gives the stated period, without asserting minimality.
\end{proof}
\section{The multiplier polynomial}\label{digit}
\begin{proof}[Proof of Theorem~\ref{B}]
All power series congruences below are coefficientwise. Let $R(Y)=(\theta+Y+d)U(Y,z)$ using the rational lift. Define $\Phi(n)=b^{(p-1)n}g_{pn}/g_n$, which is the factorial quotient with the geometric part removed. Consecutive differences of $p^3 n^3g_n W_*(n)$ yield
\begin{equation}\label{block}
 260\,\Phi(X)(b^{1-p})^X R(pX)-\epsilon p(260X+23)
 =p^3\big(zH(X)W_*(X+1)-X^3 W_*(X)\big).
\end{equation}
For $X=0$ the absent lower endpoint contributes zero. At positive integers the ratios defining $R$ are the consecutive factorial ratios. The identity holds in restricted series by the construction below and uniqueness, since a nonzero series cannot vanish at all $p^i$ by dominance of its lowest nonzero coefficient as $i\to\infty$.

Write $H_j^*=\sum_{a=1}^{p-1} a^{-j}$ and let $P_j(X)$ be the power sum $\sum_{i=0}^{X-1}i^j$. In the basis of falling factorials the sum of $i^{\underline r}$ is $X^{\underline{r+1}}/(r+1)$, so the coefficient loss is at most $\lfloor\log_p(j+1)\rfloor$. Removing multiples of $p$ and cancelling the constant factorials gives
\[
 \log\Phi(X)=\sum_{j\ge1}\frac{(-1)^{j-1}p^j}{j} H_j^*
                       \big(P_j(4X)-4P_j(X)\big).
\]
This follows at nonnegative integers by taking logs of the unit factors $1+pi/a$. Each term has valuation at least $j-v_p(j)-\lfloor\log_p(j+1)\rfloor$, which tends to infinity. Hence exponentiation defines the required series. The complete sums vanish modulo $p$ for $1\le j<p-1$, and the pairing $a,p-a$ gives
\[
 2H_1^*=\sum_{a=1}^{p-1}\left(\frac1a+\frac1{p-a}\right)
 \equiv-pH_2^*-p^2H_3^*\equiv-pH_2^*\pmod{p^3}.
\]
We need the third digit here, since the first power sum in the logarithm has a factor $p$. The first two terms therefore give, using $P_1=(X^2-X)/2$ and $P_2=(2X^3-3X^2+X)/6$,
\[
 \Phi(X)\equiv 1-10p^2H_2^* X^3\pmod{p^4}.
\]
Here $j=3$ also has an extra factor of $p$.

More generally, modulo $p^{p-1}$ the logarithm has degree at most $p-2$, and every degree $i$ has valuation at least $i$. For $j\le p-2$ use the extra factor and $\deg P_j\le j+1$. For $j=p-1$ only the leading falling factorial can have a denominator $p$. Its numerator $X^{\underline p}$ reduces to $X^p-X$ and the mixed difference cancels modulo $p$ by Fermat. At $j=p$ use $p\mid H_p^*$. From $p+1$ through $2p-1$ the loss is at most one. For $j\ge2p$ the increasing lower bound $j-2\log_p(j+1)$ exceeds $p-1$. These estimates also justify the preceding truncation at four. Exponentiation preserves the degree bounds, since terms of exponential index at least $p-1$ vanish at this precision by $v_p(i!)\le i/(p-1)$ and $\log\Phi\in p^3\Zp\langle X\rangle$.

The expansion of $(b^{1-p})^X$ has the same degree bounds by the factorial estimate, treating $i=p-1$ separately. The coefficients of $R(pX)$ in degree $i$ are divisible by $p^i$ by the unit denominators. Thus the left side of \eqref{block} modulo $p^{m+3}$ has degree at most $m+2$ for $1\le m\le p-4$. If $W_*$ has nonzero reduction of degree $j$ modulo $p^m$, the expression in parentheses on the right has degree exactly $j+3$ since $z-1=-325/324$ is a unit. Hence $j\le m-1$.

In degrees zero through two, divide the coefficient of $X^i$ in \eqref{block} by $p^i$ before reducing modulo $p$. Since $\log(b^{1-p})/p\equiv-Q$, this gives $r_0=0$, $r_1=\epsilon$, $r_2=Qr_1$. Degree three gives
\[
 (z-1)W(1)=260(r_3-Qr_2+Q^2r_1/2)\quad\bmod p .
\]
Now write $W_*(X)=W(1)+pc(X-1)\bmod p^2$. In degree four divide by $p^4$. The factorial term of degree four in $\Phi$ makes no contribution because $R(0)\equiv0$. Its cubic term contributes $\mu r_1$. We get
\[
 (z-1)c=260(r_4-Qr_3+Q^2r_2/2-Q^3r_1/6+\mu r_1)\quad\bmod p,
\]
as stated. The numerator of $U$ first meets its three zeros at factor indices $\lfloor p/4\rfloor,(p-1)/2,\lfloor3p/4\rfloor$. Indeed they occur at the multiples $p,2p,3p$ among $4i+1,4i+2,4i+3$. Thus $u_0,u_1$ vanish beyond half length, proving Theorem~\ref{B}.
\end{proof}

\section{The prime test and its scope}
Combining degree three with Theorem~\ref{A} gives the following remaining condition for Sun's formula under \eqref{hyp},
\begin{equation}\label{test}
 9(2I^2u_0-2Iu_1+2QIu_0-Q^2)
   =200\sum_{k=1}^{(p-1)/2}(-1)^k/k^2\quad\bmod p .
\end{equation}
Indeed $(256-b)5/(72\cdot260)=200/9$. The alternating sum is $2\epsilon E_{p-3}$ by Fermat's theorem and the Euler polynomials $\mathcal E_j$ with generating series $2e^{xt}/(e^t+1)$. Sum the identity $\mathcal E_j(x+1)+\mathcal E_j(x)=2x^j$ with alternating signs from one through $(p-1)/2$, using $\mathcal E_j(1)=0$ for positive even $j$ and $\mathcal E_j(1/2)=2^{-j}E_j$. This verifies both implications. For instance at $p=17$ the alternating sum is $16$ modulo $17$ as evaluated by the code below. The slope does not evaluate the constant term. The comparison is applied in \S\ref{exact23}. The general prime-field evaluation will follow in \S\S\ref{ordinary}--\ref{inert}.

\section{Division with three residual coefficients}\label{obs23}
\begin{proof}[Proof of Theorem~\ref{D}]
Denote the left side of \eqref{block} by $B$. It exists independently of any interpolation of $W$. Indeed at $a\ge0$ it is
\[
 B(a)=\frac{S_b(p(a+1))-S_b(pa)}{g_a}-\epsilon p(260a+23).
\]
This follows by writing $g_{pa+i}/g_{pa}$ as the product of $i$ consecutive ratios. The argument for $\Phi$ above supplies the restricted series. At $p=5,13$ use $(260(\theta+Y)+23)U$ in place of $260R$, avoiding division by $260$.

Put $\mathcal D J=zH(X)J(X+1)-X^3J(X)$. For a monomial $X^j$ the image has degree $j+3$ and top coefficient $z-1$, a unit here. Modulo any $p^m$ the input truncates to a polynomial. Subtract the leading coefficient divided by $z-1$ times $\mathcal D X^{j}$ at degree $j+3$ and continue until degree at most two remains. Uniqueness follows from the leading coefficient test even over $\mathbb Z/p^m$. Thus the quotients and remainders are compatible under reduction. Their limit gives $B=\mathcal D J+L$ with the asserted properties, including restrictedness since each reduction is polynomial. Modulo $p^3$ the degree estimate above gives $\deg B\le2$, so $J\equiv0\bmod p^3$.

If \eqref{hyp} holds, \eqref{block} forces $L=0$. Conversely, multiply the decomposition at $a$ by $g_a$. Since $zH(a)g_a=(a+1)^3g_{a+1}$, summing gives
\begin{equation}\label{sum23}
 S_b(pn)-\epsilon p S_b(n)=n^3g_n J(n)+\sum_{0\le a<n}g_aL(a).
\end{equation}
Taking $W_*=J/p^3$ when $L=0$ proves the converse.
\end{proof}
The same triangular argument at precision $p^{m+3}$ shows that the reduction of $J/p^3$ has degree at most $m-1$ for $m\le p-4$, even before the vanishing of $L$ is known.

\section{A uniform certificate to thirty-two digits}\label{finite23}
\begin{proof}[Proof of Theorem~\ref{C}]
For $p\ge37$ the estimates in the proof of Theorem~\ref{B} already give $\deg B\le31\bmod p^{32}$ without assuming \eqref{hyp}. For the smaller primes we first derive a bound valid for all $p\ge5$. At logarithmic index $j$ the valuation lower bound
$j-v_p(j)-\lfloor\log_p(j+1)\rfloor$ is at least $(j+1)/2$.
For $j=1,\ldots,6$ the respective lower bounds are $1,2,3,3,3,5$. For $7\le j\le 10$ the two losses together are at most two. For $j\ge11$ use $2\log_5(j+1)\le(j-1)/2$. Thus the degree-$i$ coefficient of $\log\Phi$ has valuation at least $i/2$ and the constant and linear terms vanish by the difference of power sums. In its exponential the factorial loss in total degree $i$ is at most $i/8$, as each factor has degree at least two. For $(b^{1-p})^X$ and, when $z\equiv1\bmod p$, for $z^X$, the valuation is at least $i-i/4$ in degree $i$. In $260R(pX)$ it is at least $i$. These bounds survive multiplication with the common lower bound $3i/8$.

Set $e=z$ for $p=5,13$ and $e=1$ otherwise. Interpolate $e^XB(X)$ on $0,\ldots,N-1$ with $N=128$ below $37$ and $N=32$ otherwise. Compute modulo $p^{32}$ using the identity
\[
 \Phi(a)=\frac{L(4a)}{L(a)^4},\qquad
 L(t)=\prod_{0\le i<t}\prod_{j=1}^{p-1}(pi+j).
\]
Indeed the omitted factors in the two factorials cancel the original factorial quotient. In the remaining short sum, starting from numerator and denominator one for the unweighted ratio, multiply them at step $k=pa+i$ by $4(4k-3)(4k-2)(4k-1)$ and $bk^3$ respectively. Multiply the running weighted numerator by the same denominator factor, then add the new ratio numerator times $260k+23$. This gives all samples by unit division.

For the small primes the interpolation is computed with $288$ digits. Its Newton coefficient at index $i$ is the $i$th forward difference at zero divided by $i!$, losing at most $v_p(127!)$ digits. The resulting polynomial modulo $p^{32}$ is exact even though the nodes may agree modulo $p$. Indeed the interpolant of each monomial is its monic remainder modulo $\prod_{i<N}(X-i)$, which has integral coefficients. All monomials of degree at least $N$ in the input already vanish at precision $32$. This also explains the use of $32$ digits directly when $N=32$.

Find a polynomial $J_e$ solving
\[
 e^XB(X)\equiv (z/e)H(X)J_e(X+1)-X^3J_e(X)\pmod{p^{32}} .
\]
When $e=1$ use the division of Theorem~\ref{D}. When $e=z$ the cubic terms cancel and the leading term on $X^j$ is $(j+3/2)X^{j+2}$ by expanding $(X+1)^j$. Divide from the top, separating the $p$-part of $2j+3$ before inverting its unit part. The sum of these losses is at most $v_p(255!)\le63$. More directly, the final subtraction tests the entire identity modulo $p^{32}$.

For the 428 primes the residual coefficients were all zero at this precision. In every case $p^3\mid J_e$ coefficientwise. Set $V_p=e^{-X}J_e/p^3$ with representatives lifted to integers before dividing. The constant term reduces to $5bE_{p-3}/72$ by the alternating sum test of \S5 and all positive-degree entries reduce to zero. The computation also gives
\[
 V_p(X)\equiv V_p(0)+pc_pX\pmod{p^2},\qquad
 c_p=\frac{[X]J_e-(e-1)J_e(0)}{p^4}\bmod p ,
\]
since $\log e\equiv e-1\bmod p^2$ and the coefficients from degree two onward of $J_e$ vanish modulo $p^5$. In the small-prime calculation the rows are
\[
\begin{array}{c|rrrrrrrrr}
p&5&7&11&13&17&19&23&29&31\\\hline
V_p(0)\bmod p&0&5&7&3&7&17&10&25&30\\
c_p&2&1&10&2&2&17&15&17&30
\end{array}
\]
Multiplication by $e^{-X}$ and summation as in \eqref{sum23} now give the congruence for all $n$. Division costs $3+C_p(n)$ digits, giving the stated domain.

The only zero slope is at $617$. At every other prime,
$(V_p(x)-V_p(y))/(p(x-y))$ reduces to $c_p$ because every integral restricted series has integral divided differences. For $p=617$ the next comparison gives
\[
 f(X)=(V_p(X)-V_p(0))/p^2\equiv60X+225X^2\bmod p .
\]
Indeed $[X]J_1/p^5$ and $[X^2]J_1/p^5$ reduce to $60,225$, and the higher coefficients of $J_1$ are divisible by $p^6$. By Hensel's lemma $f'$ has a unique zero $s$ since its reduction is $60+450X$. Expand about $s$. Both the constant and linear coefficients of $f(s+Y)-f(s)$ vanish. Its quotient by $225Y^2$ is $1+pA(Y)$ with $A$ integral restricted. The binomial expansion of the square root converges in coefficient norm as $\binom{1/2}j$ is $p$-integral (take limits from nonnegative integral upper entries). Put $u(x)=(x-s)\sqrt{1+pA(x-s)}$. This differs from $x-s$ by $p$ times an integral restricted series, hence preserves distances. Each target has a unique preimage by Hensel lifting the simple root modulo $p$. Substitution proves the square formula.
\end{proof}

For example $n=p^9$ has $C_p(n)=27$ for every prime in the range since multiplication by four causes no carry. Thus two digits of $W(n)$ are determined in this case. In this finite calculation the corresponding precision at $n=p^{10}$ does not suffice even for one digit. Neither the polynomial remainder test at fixed precision nor its verification at a finite list of primes proves the uniform statement.

\section{Vanishing of the remainder}\label{exact23}
We now prove Theorem~\ref{E}. Use $N=256$, $w=1/b$, $z=Nw=-1/324$, $t=\pm5\sqrt{13}/18$, $\tau=(1-t)/2$, $m=13$, $\xi^2=-m$ and $f(X)=260X+23$. Thus $z=4\tau(1-\tau)$ and $t^2=1-z$. We use both choices of $t$.

\subsection{The two eigenlines}
Here CM means complex multiplication. The differential $\eta$ below is the invariant differential on the elliptic curve and $H^1_{\mathrm{dR}}$ denotes first algebraic de Rham cohomology. We use its Gauss--Manin connection $\nabla$, which differentiates a relative cohomology class as the parameter varies \cite{katzoda}. The parameter vector field is $\theta=z\,d/dz$ with $z=4\tau(1-\tau)$. In particular
\[
 \theta\tau=\frac{\tau(1-\tau)}{1-2\tau},\qquad t=1-2\tau .
\]
Thus the calculations in this subsection are made off $t=0$ in characteristic zero. We will work directly with the smooth parameter $t$ when the reduction lies over $t=0$. Products such as $\eta\nu$ refer to the symmetric algebra on $H^1_{\mathrm{dR}}$, and $\nabla$ acts on products by the Leibniz rule.

Translate $Y^2=x_0^3+x_0^2+\tau x_0/4$ by $x=x_0+1/3$. Then $Y^2=L(x)=x^3+P_0x+Z$ with
\[
 P_0=\tau/4-1/3,\qquad Z=2/27-\tau/12,\qquad
 \Delta_0=4P_0^3+27Z^2=-(t-1)^2(t+1)/128.
\]
For $\eta=dx/Y$ the derivative in cohomology has the form $\nabla_\theta\eta=(u+vx)\eta$. Indeed differentiate at fixed $x$ to obtain $-(x\theta P_0+\theta Z)dx/(2Y^3)$ and subtract $(u+vx)\eta$. For this to equal $d(M/Y)$ one needs
\[
 -x\theta P_0-\theta Z=2(u+vx)L+2M'L-ML'.
\]
Writing $M=M_0+M_1x+M_2x^2$, coefficients in degrees $4,3,2$ give $M_2=-2v$, $M_1=2u$, $3M_0=-4P_0v$. Degrees $1,0$ then yield
\[
 u=-\frac{2P_0^2\theta P_0+9Z\theta Z}{2\Delta_0}
    =-\frac{3t+1}{24t},\quad
 v=\frac{9Z\theta P_0-6P_0\theta Z}{2\Delta_0}=\frac1{2t}
\]
using $\theta\tau=\tau(1-\tau)/t$.

\begin{lemma}\label{eigen23}
There is a degree-$13$ endomorphism with eigenvectors $\eta$ and
$\nu=\nabla_\theta\eta+(23/520)\eta$, of eigenvalues $\xi,-\xi$.
\end{lemma}
\begin{proof}
Here is a short exact certificate over $\mathbb Q(t)$, reproduced by \texttt{cm.py}. Seek a normalized abscissa $R=U/B_0$ with $U,B_0$ monic coprime of degrees $m,m-1$ and
\begin{equation}\label{isogeny23}
 L(U'B_0-UB_0')^2
 =B_0(U^3+m^2P_0UB_0^2-m^3ZB_0^3).
\end{equation}
Here $L=L(x)$ multiplies the squared polynomial. Substitute $R=xh(1/x)$, $h(0)=1$, $h'(0)=0$. For $j=2,\ldots,2m-1$, truncate $h$ just before degree $j$ and append the coefficient
\[
 \frac{[q^j]\big((1+P_0q^2+Zq^3)(h-qh')^2-h^3
                        -m^2P_0q^2h+m^3Zq^3\big)}{2j+1}.
\]
Indeed a new term $h_jq^j$ changes the numerator by $-(2j+1)h_j$. Determine $B^*=1+\sum_{i=1}^{m-1}b_iq^i$ by setting $[q^j]B^*h=0$ for $m+1\le j<2m$. Reverse $B^*$ in degree $m-1$ and $B^*h\bmod q^{m+1}$ in degree $m$ to obtain $B_0,U$. Substitution checks \eqref{isogeny23}, coprimality and
\[
 \rho=-b_1=(13+126t/5)/6,\qquad u+v\rho/(2m)=-23/520.
\]
These are finite polynomial operations. In particular the certificate tests the entire identity after constructing the candidate by truncation.

The map $(x,Y)\mapsto(R/\xi^2,R'Y/\xi^3)$ preserves the curve by \eqref{isogeny23}. It fixes infinity, so is an endomorphism, of degree $m$ by its abscissa. Its pullback on $\eta$ is multiplication by $\xi$. For kernel $\mathcal H$,
\[
 R(P)=x(P)+\sum_{Q\in\mathcal H\setminus\{0\}}
                (x(P+Q)-x(Q)).
\]
Indeed both functions are invariant under kernel translations and have the same principal part at infinity since $R=x+O(1/x)$. All poles are kernel points, and the constant difference vanishes at infinity after cancellation. The nonzero kernel points occur in opposite pairs, giving double roots of $B_0$ at their common abscissas. Thus $\sum_{Q\ne0}x(Q)=\rho$. Translation acts trivially on first de Rham cohomology (equivalently on periods over $\mathbb C$). Hence $[R\eta]=[(mx-\rho)\eta]$. Pulling back $x\eta$ now gives $(mx-\rho)\eta/\xi$, so $(x-\rho/(2m))\eta$ has eigenvalue $-\xi$. The displayed value of $u+v\rho/(2m)$ finishes the proof.
\end{proof}

\subsection{Regular parameters}
Set $\mathcal A=\Zp\langle X\rangle$, $G_j=(4j)!/j!^4$ and
\[
 K_aQ=X^3Q(X)-NaH(X)Q(X+1),\qquad
 T_w f=\sum_{i=0}^{p-1}w^i\Phi_i(X)f(pX+i),
\]
where $a,w$ are parameters and $Q,f$ are functions in the indicated variable. The symbol $Q$ in $K_a Q$ is a test function, distinct from the residue $q_p(b)$. For $0\le i<p$ the formula for $\Phi_i$ is
\[
 \Phi_i(X)=\Phi(X)\prod_{k=1}^i
 \frac{4(4pX+4k-3)(4pX+4k-2)(4pX+4k-1)}{(pX+k)^3}.
\]
The factorial recurrence gives $\Phi_i(j)=G_{pj+i}/G_j$ for $j\ge0$. Here $\Phi_0=\Phi$ and $T_w f=260\Phi R(pX)$ in the notation of \S\ref{digit}. For any $p\ge5$ we have
\[
 \Phi_0\in1+p^3X\mathcal A,\qquad
 v_p([X^j]\Phi_0)\ge j/2,\qquad [X^j](\Phi_i/\Phi_0)\in p^j\Zp.
\]
We recall the estimate from \cite[Lemma 3.1]{multipub} with its proof, since losing a fraction of a digit per degree affects the branch calculation. The $s$th summand in $\log\Phi$ from \S\ref{digit} has degree at most $s+1$ and valuation at least
\[
 b_s=s+v_p(H_s^*)-v_p(s)-\lfloor\log_p(s+1)\rfloor .
\]
For $p=5$ the lower bounds for $s=1,\ldots,9$ are $3,3,4,3,4,6,7,7,9$ by the complete sum and pairing arguments. For $s\ge10$ use $v_p(s)\le s/5$ and $\lfloor\log_p(s+1)\rfloor\le(s+1)/5$. For $p\ge7$, $s\ge 8$ use $(5s-1)/7$ in the same way. For $s=1,\ldots,7$ at those primes the respective uniform bounds $3,3,4,5,6,5,6$ suffice. Thus $b_s\ge3$ and $b_s\ge (s+1)/2+1/4$. On exponentiating a product of $k$ such terms loses at most $(k-1)/4$ digits from $k!$. The last assertion about $\Phi_i/\Phi_0$ follows by expanding the $i$ consecutive ratios, whose denominator factors are units at zero. For $w,a\in\Zp^\times$ with $w/a\in1+p\Zp$, also $w^p/a\in1+p\Zp$. For a scalar $\gamma$ put
\[
 G_\gamma(X)=(w^p/a)^X T_wf-\gamma(w/a)^X f(X).
\]
Thus for $a=w$, $G_{\epsilon p}$ is $B$ of \S\ref{obs23} and $K_w=-\mathcal D$.

The regular residue classes for $u$ are those with $|u|_p=|1-Nu|_p=1$. At such a point let
\[
 e_i(u)=\nabla_\theta^i(\eta^2),\qquad 0\le i\le2 .
\]
If the chosen lift of Frobenius takes the point $u$ and its sheet to $u^p$ and the lifted sheet, write $\mathcal F_u$ for the geometric pullback from the latter fibre to the former on $\operatorname{Sym}^2 H^1_{\mathrm{dR}}$. Here geometric pullback means the map in cohomology induced by the relative $p$-power Frobenius of the special fibre. We specify its realization below. Rows are coefficient vectors in the ordered frame $(e_0,e_1,e_2)$.

\begin{lemma}[Comparison for the quartic family]\label{quartcompare}
Let $u$ vary, put $z=Nu$ and $z'=Nu^p$, and write $F(u)$ for the three rows of $T_u(1),T_u(X),T_u(X^2)$ after reduction by $K_{u^p}$ in the basis $1,X,X^2$. On the double cover $z=4\tau(1-\tau)$ of the regular locus, this matrix gives $c$ times the inverse of the pullback by relative Frobenius on the symmetric square of the first cohomology of the elliptic curve of \S\ref{exact23}. The frames consist of $\nabla_\theta^i(\eta^2)$ for $0\le i\le2$. The constant $c$ belongs to $\mathbb Q_p^\times$ and $c^6=p^{12}$. One has
\[
 (\det F(u))^2=p^6\left(\frac{1-z'}{1-z}\right)^3,\qquad
 F(u)^t M(z) F(u)=p^2 M(z'),
\]
where $M$ is the matrix of \S\ref{pair} with $h=3/16$ in characteristic zero.
\end{lemma}
\begin{proof}
We give the argument underlying \cite[Lemma 3.2]{multipub}, keeping track of the regular domain and of how to change lifts. At the two ends of the digit block the recurrence for $G_i$ gives
\[
 T_uK_uQ=p^3 K_{u^p}(\Phi_0(X)Q(pX)).
\]
To see the cancellation write the summand for index $i$ as
\[
 u^i\Phi_i(X)(pX+i)^3 Q(pX+i)
 -u^{i+1}\Phi_i(X)NH(pX+i)Q(pX+i+1).
\]
The second term is the negative of the first at $i+1$ for $i<p-1$ since $(pX+i+1)^3\Phi_{i+1}=NH(pX+i)\Phi_i$. The first term at zero is $p^3X^3\Phi_0(X)Q(pX)$. At the last endpoint one uses
$(X+1)^3G_{p(X+1)}/G_X=NH(X)\Phi_0(X+1)$ on integer $X\ge0$, and then uniqueness. Thus the last summand is $-p^3u^p NH(X)\Phi_0(X+1)Q(p(X+1))$. The other relation needed is
\[
 (\theta+pX)T_uV=T_u((\theta+X)V)
\]
for a polynomial $V$ with variable coefficients, with $\theta=u\,d/du$ acting on coefficients. This follows term by term from $\theta u^i=i u^i$.

Let $R_j(u)$ be the remainder row of $X^j$ modulo $K_u$ and put
\[
 C(z)=\begin{pmatrix}0&1&0\\0&0&1\\
   3z/(32(1-z))&11z/(16(1-z))&3z/(2(1-z))
 \end{pmatrix}.
\]
Since $(\theta+X)K_uQ=K_u((\theta+X)Q)$, one gets
$R_{j+1}=\theta R_j+R_jC(z)$. Here the last row comes from $X^3=zH(X)$ in the quotient. Induction gives a denominator $(1-z)^j$ and integral numerators of degree at most $j$. In particular the reduction for regular integral units agrees with the convergent reduction of \S\ref{obs23}.

On $|u|_p\le p^\delta$, $|1-z|_p\ge p^{-\delta}$ with $0<4p\delta<1/8$, the difference $1-z'-(1-z)^p$ has norm at most $p^{-1+p\delta}$. Thus $|1-z'|_p\ge p^{-p\delta}$ and the norm of $R_j(u^p)$ is at most $p^{2p\delta j}$. The degree-$j$ coefficient before reduction of a row of $T_u$ has norm at most $p^{(p-1)\delta-j/2}$ by the preceding estimates, since the coefficient of $X^a$ in $(pX+i)^l$ is divisible by $p^a$. This proves uniform convergence on a strict neighbourhood, also at zero. The two operator identities and differentiation of the convergent reductions give
\[
 \theta F=C(z)F-pF C(z').
\]
At zero the reduction is by $X^3$. The logarithm of $\Phi_0$ has vanishing linear term by the cancellation in $P_s(4X)-4P_s(X)$. It is also odd. Indeed for $B(y)=\prod_{j=1}^{p-1}(1+py/j)$ one has $B(-1-y)=B(y)$ by reversing the factors. The polynomial sums of the terms of $\log B$ extend the block sum $\sum_{i=0}^{n-1}\log B(i)$ to negative $n$ as the negative sum from $n$ to $-1$. Reflection therefore makes this function odd and the linear combination at $4n,n$ remains odd. Thus $F(0)=\operatorname{diag}(1,p,p^2)$.

Taking the trace in the matrix equation gives
$\theta\log\det F=3z/(2(1-z))-3pz'/(2(1-z'))$ near zero, proving the determinant formula there and then on the connected domain. Direct multiplication gives $\theta M+C^t M+MC=0$. For $D=F^t M(z)F-p^2 M(z')$ we obtain
$\theta D=-p(C(z')^tD+DC(z'))$. Now $D(0)=0$, and the equation for a first nonzero coefficient of degree $j>0$ is $j$ times that coefficient plus a nilpotent operator on it, since $C(0)$ is nilpotent. This proves the second identity throughout the domain.

For the geometric step take the family over the $\tau$-line with $0,1,\infty$ deleted. It is the smooth projective cubic with the indicated origin and discriminant $\tau^2(1-\tau)$, admitting the same lift over $\Zp$. The base is smooth and separated and the family is a relative complete intersection in the projective plane, so the hypothesis of \cite[Corollary 3.4.8.6]{etesseone} holds. We use smooth projective liftable direct image and base change for the constant isocrystal \cite[Theorem 3.1]{etesse}. In detail, apply (3.1.1) with $i=1$ to the constant coefficient object. It supplies the overconvergent first direct image and identifies the underlying convergent crystal after inverting $p$. By (3.1.2) this commutes with base change to each closed point. The smooth lift computes the underlying cohomology and connection by the de Rham comparison \cite[Chapter 7]{bo}. In particular the horizontal Frobenius on the direct image specializes to pullback by relative Frobenius on the special fibre after this comparison. The extra removal of $\tau=1/2$ below is solely for the cyclic frame and its lift. The cohomology and Frobenius themselves exist on a neighbourhood of that section. Its Taylor isomorphism supplies horizontal frames on open residue discs of good points. The exact differential in \S\ref{inert} below, an identity in the variable $\tau$ over $\mathbb Q$, gives
$\nabla_\theta^2\eta=z(\nabla_\theta\eta/2+3\eta/64)/(1-z)$. Differentiating the square gives $C(z)$ in the asserted frame. This frame is cyclic away from $z=0,1,\infty$ because the coefficient of $x\eta$ in $\nabla_\theta\eta$ is $1/(2t)$.

Delete also $\tau=1/2$. The lift covering $u\mapsto u^p$ is
\[
 1-2\tau^\sharp=(1-2\tau)^p
           \left((1-z')/(1-z)^p\right)^{1/2}.
\]
The root congruent to one converges by the norm estimate above. Pulling the digit matrix back to the $\tau$-line, its inverse and the geometric pullback are now intertwiners in the same direction by the displayed differential equation. Explicitly, let $e$ be the column of the three frame elements and denote the lifted column by $e^\sharp$. The map $\mathcal T_u$ represented by $F$ sends $e_i$ to $\sum_j F_{ij}e^\sharp_j$. The equality
\[
 \nabla_\theta(F e^\sharp)=(\theta F+pF C(z'))e^\sharp
     =C(z)F e^\sharp
\]
is exactly horizontality. Thus $\mathcal T_u^{-1}$ goes from the lifted fibre to the original fibre, in the same direction as $\mathcal F_u$. Its invertibility on the regular locus follows from the determinant formula. The geometric object and the digit matrix are defined over $\mathbb Q_p$ on the same curve after restriction to a common strict neighbourhood.

We verify the uniqueness assumptions of \cite[Lemma 2.3.6 and Remark 2.3.7]{ked}. The four deleted points have distinct residues for $p\ge5$, and there exists a rational residue disc disjoint from them. Triviality there follows from the Taylor isomorphism. In $\tau$ the rank-two equation has exponents $0,0$ at zero and one, $1/4,3/4$ at infinity and ordinary behaviour at $1/2$. Their symmetric sums have denominators prime to $p$. To check irreducibility first work over $\mathbb C$. At zero and one the local monodromies are nontrivial unipotents, since two independent holomorphic solutions would have a holomorphic Wronskian whereas it equals a nonzero constant times $1/(\tau(1-\tau))$. The fixed lines differ, since otherwise the product would have eigenvalue one, contrary to the exponents at infinity. In the basis of the two lines the Zariski closures of their powers contain the two opposite triangular unipotent groups. Their action on degree-two forms is irreducible, as is seen by applying both raising and lowering operators to the three diagonal weights. A rational differential submodule over an extension of $\mathbb Q_p$ would be defined by finitely many rational functions, with coefficients generating a finitely generated field over $\mathbb Q$. Embedding that field in $\mathbb C$ gives the excluded submodule. Finally the change from the power lift in $\tau$ to $\tau^\sharp$ uses the Taylor isomorphism on a sufficiently small strict neighbourhood. This verifies all assumptions. Uniqueness applied to the two maps from the lifted frame yields a constant $c\in\mathbb Q_p^\times$ such that
\[
 \mathcal T_u^{-1}=c^{-1}\mathcal F_u,\qquad
 \mathcal T_u=c\,\mathcal F_u^{-1}.
\]
The scalar is common to the sheets because the comparison is on the connected punctured $\tau$-line.

Choose a Teichm\"uller unit $a_0$ with $Na_0\not\equiv1\bmod p$. Its two sheets have distinct reductions and are defined over an unramified extension of degree at most two. The lift permutes them by arithmetic Frobenius. The determinant of two successive geometric pullbacks on first cohomology is $p^2$ by the cup product, hence $p^6$ on the symmetric square. The digit matrix is the same on both sheets. Therefore $(\det F(a_0))^2=c^6/p^6=p^6$, as required.
\end{proof}

For nearby regular parameters $u,v$ with $u/v\in1+p\Zp$, multiplication by $(u/v)^X$ carries $K_u Q$ to $K_v((u/v)^XQ)$. Indeed
\[
 K_v((u/v)^X Q)=(u/v)^X\{X^3Q(X)-NuH(X)Q(X+1)\}.
\]
Its matrix on the quotient implements Taylor transport. Indeed for the $i$th frame element it sums the rows $R_{i+j}(v)$ with coefficients $\log(u/v)^j/j!$, the covariant Taylor expansion by the recurrence above. The pairing is preserved by transport since $\theta M+C^tM+MC=0$. Thus the closed matrix at $w$, induced by $f\mapsto(w^{p-1})^XT_w f$, has the same pairing multiplier $p^2$ as the open matrix. Let $F_{\rm cl}$ denote the closed matrix and let $e=(C_0,A_0,0)$ be an affine eigenrow, $A_0\ne0$, $eF_{\rm cl}=\gamma e$. In $M x=e^t$ the third row gives $x_1=0$ and the second gives $x_2=-A_0/(1-z)$. Thus
\[
 e M^{-1}e^t=-A_0^2/(1-z)\ne0,\qquad
 F_{\rm cl}M^{-1}F_{\rm cl}^t=p^2M^{-1}.
\]
The latter follows by inversion of $F_{\rm cl}^t M F_{\rm cl}=p^2 M$. Evaluating it on $e,e^t$ gives $\gamma^2=p^2$.

Let $p\ne5,13$. Both $t,\xi$ belong to an unramified extension since $13$ and $t$ are units. The curve has good reduction by $\Delta_0$, so its endomorphism extends to the smooth proper elliptic model \cite[Chapter IV]{advanced}. The lift followed by closing at $w$ gives the conjugate fibre since the sheet in its residue disc is unique. The closed map is therefore the scaled inverse of the geometric pullback to the original fibre.

In this frame $f(\nabla_\theta)\eta^2=520\eta\nu$ on either sheet. Naturality intertwines the endomorphism with its Frobenius conjugate, so on first cohomology the two eigenlines are preserved or exchanged according to $\lambda=(\frac{-13}{p})=1$ or $-1$. This uses their characteristic-zero eigenvalues $\xi,-\xi$. Indeed if $\varphi$ is the endomorphism, then
$\operatorname{Fr}\circ\varphi=\varphi^{(p)}\circ\operatorname{Fr}$ on the special fibre. Pullback reverses composition. The $\xi$-eigenvector therefore passes to the eigenspace with that same scalar over the coefficient field. Its label on the conjugate curve depends on whether $\sigma(\xi)=\xi$ or $\sigma(\xi)=-\xi$, where $\sigma$ is arithmetic Frobenius. In either case the product of opposite eigenlines is carried to the corresponding product. Since the affine row $f$ represents $520\eta\nu$ at both endpoints, it is an eigenrow. In the frame $\eta^2,\eta\nu,\nu^2$ the determinant of the scaled symmetric square is $\lambda\gamma^3$, by multiplying the three factors and accounting for the possible interchange of the outer products. To check the frame change, expand the three derivatives as
$\eta^2$, $2\eta\nabla_\theta\eta$ and
$2(\nabla_\theta\eta)^2+2\eta\nabla_\theta^2\eta$.
Since $\nabla_\theta\eta=\nu-(23/520)\eta$, the change is triangular with entries $1,2,2$. It consequently has determinant $4$ on each sheet.

To fix the sign take $a_0$ the Teichm\"uller representative of $w$. The transfer at $a_0$ is conjugate to the closed transfer at $w$ since
$T_{a_0}((w/a_0)^X f)=(w^p/a_0)^X T_w f$. By Lemma~\ref{quartcompare}, using the square root normalized at zero as in \cite[Proposition 5.1]{multipub}, the determinant divided by $p^3$ at a variable $u$ before closing is
\[
 (1-Nu)^{3(p-1)/2}
       \left(\frac{1-Nu^p}{(1-Nu)^p}\right)^{3/2}.
\]
The second factor is the binomial branch congruent to one, with the sign fixed by the value at zero. At $u=a_0$ the square is one. Its reduction therefore identifies the value as $(\frac{1-z}{p})$. Equating determinants gives
\[
 \gamma/p=\left(\frac{-13}{p}\right)\left(\frac{1-z}{p}\right)
          =\epsilon,\qquad 13(1-z)=(65/18)^2 .
\]
Since the class of $f$ is the eigenrow, the class of $B=(w^{p-1})^XT_w f-\epsilon p f$ in the quotient by the image of $K_w$ is zero. Consequently $B=\mathcal D J$ exactly. The degree argument at precisions three and four in \S\ref{digit} applies already at $p\ge7$ here, since the factorial and exponential estimates use only $4\le p-1$ and $260$ is a unit. It gives $J\in p^3\mathcal A$ and $J\equiv J(0)\bmod p^4$. Thus $W_*=J/p^3$ by \eqref{sum23}. Its first digit at $7,11$ agrees with Theorem~\ref{C} by uniqueness of regular division.

\subsection{The two branch primes}
Let $p=5$ or $13$, $a=1/N$. Now $G_{\epsilon p}=z^XB$. On $X^{j-2}$ with $j\ge2$ the leading term of $K_a$ is $-(2j-1)X^j/2$. Descending division of a polynomial of degree $j$ produces a quotient and a linear remainder, with loss at most
\[
 L_j=\sum_{i=2}^jv_p(2i-1)=v_p((2j)!)-v_p(j!)
                \le j/(p-1)+\log_p(2j).
\]
Use $L_0=L_1=0$. The bound follows by counting odd multiples of each power of $p$. Hence the division extends termwise to series with coefficient valuations at least $j/2-O(1)$, including both terms defining $G_\gamma$. We denote the remainder by $\operatorname{rem}_*$.

We explain why the comparison on the branch disc used in \cite[(6.2)]{multipub} specializes here. Write $z(T)=1-T^2$, $\tau=(1-T)/2$. The curve has good reduction on $|T|_p<1$ since $\Delta_0$ is a unit. Horizontal dual sections $h$ on this disc give three independent solutions $y=\langle\eta^2,h\rangle$ of $(\theta^3-zH(\theta))y=0$ by cyclicity off $T=0$. The coefficient of $T^{j-4}$ in the operator on $T^j$ is $-j(j-1)(j-2)/8$, using $\theta=-(1-T^2)(d/dT)/(2T)$. Initial coefficients of degrees $0,1,2$ thus determine the analytic solution, since the displayed leading coefficient is nonzero for every integer $j\ge3$ in characteristic zero. The map from the three-dimensional solution space into these triples is therefore injective and hence bijective. Reflection $T\mapsto-T$ preserves the equation and acts on the triple by changing only the middle sign. The even solutions with initial triples $(1,0,0)$ and $(0,0,-1)$ are power series in $1-z=T^2$ on $|1-z|_p<1$. Their pairs $(y(1),\theta y(1))$, now in the $z$ variable, are $(1,0)$ and $(0,1)$ respectively. For them write
\[
 \mathcal Y(y,v;D)=\sum_{j\ge0}([X^j]D)(\theta^jy)(v).
\]
At $v=1$ this pairs $\operatorname{rem}_*D$ against that initial pair. For a polynomial $Q$ the operator identity $Q(\theta)z=zQ(\theta+1)$ gives
\[
 \mathcal Y(y,1;K_a Q)
 =\left.Q(\theta)\big(\theta^3-z H(\theta)\big)y\right|_{z=1}=0.
\]
For a monomial of degree $j$, evaluating the linear remainder therefore costs at most $L_j$ digits in addition to the fixed initial values. The bound $j/2-L_j\to+\infty$ proves the assertion for the series used here. A factor $\kappa^X$ for $|\kappa-1|_p\le p^{-1}$ changes $v$ to $\kappa v$ by Taylor expansion.

We claim, in the notation of \cite[(6.2)]{multipub}, that
\[
 \mathcal Y(y,z';\kappa^X T_{w_T}f)
    =c\left\langle\mathcal F(T)^{-1} f(\nabla_\theta)\eta^2(T),
                    h(T^p)\right\rangle,\qquad c^6=p^{12},
\]
where $z'=1-T^{2p}$, $w_T=z(T)/N$, $\kappa=Nw_T^p/z'$ and $\mathcal F(T)$ denotes geometric Frobenius for the lift $T\mapsto T^p$. On the annulus $p^{-\delta}<|T|_p<1$ with $4p\delta<1/8$ and $\delta$ sufficiently small, the lift in Lemma~\ref{quartcompare} and the power lift send $T$ respectively to
\[
 T^\sharp=T^p\left(\frac{1-Nw_T^p}{T^{2p}}\right)^{1/2},
 \qquad T^p .
\]
Indeed $1-Nw_T^p-(1-Nw_T)^p$ is divisible by $p$ coefficientwise, since $N^{p-1}\equiv1\bmod p$ and the intermediate binomial coefficients are divisible by $p$. The argument of the square root therefore differs from one by norm at most $p^{-1+2p\delta}$. Thus the lifts are on the same good disc and are identified by transport. Pairing the row of $T_{w_T} f$ with the horizontal section evaluates its monomials on $y$ at $Nw_T^p$ by the differential equation. The remainder rows have norm at most $p^{2p\delta j}$ here, since $|w_T|_p=1$ and $|1-Nw_T^p|_p=|T|_p^{2p}$. This is dominated by the decay $p^{-j/2}$. As the solution is even, the evaluation depends only on $z$. The identity $Nw_T^p=\kappa z'$ with $\kappa\equiv1\bmod p$ converts it to the stated left side by Taylor expansion. This proves the claim on the annulus.

On a closed subdisc $|T|_p\le p^{-\delta}$ use the $z$-disc about $1$ of radius $p^{-\min(2p\delta,1/4)}$. Differentiation costs at most $p^{1/4}$ per step there. The coefficient bound $p^{-j/2}$ persists under multiplication by $\kappa^X$ by the factorial estimate. Indeed if $D(X)=\sum_{j\ge0}D_j X^j$ has $|D_j|_p\le C p^{-j/2}$, the norm of the $j$th summand is bounded by $C\|y\|p^{-j/4}$. The same bound applies after replacing $D$ by $\kappa^X D$ since $\|\kappa-1\|\le p^{-1}$ and $v_p(j!)\le j/(p-1)$. The estimates hold for every smaller positive $\delta$, giving overlap with the annulus. Thus the left side converges locally uniformly on the whole open disc. On the right Frobenius is constant in horizontal frames by horizontality, and $T^2$ clears any pole of the affine operator. Analytic continuation therefore gives the comparison at our point.

Here are details of the comparison at a ramified argument. Let $R$ be the ring of integers of $K=\mathbb Q_p(t,\xi)$ with residue field $k_0$ and maximal ideal $\mathfrak m$. This compositum of quadratic fields has ramification index at most two and residue degree at most two. Indeed $K$ is contained in the extension generated by $\sqrt p$ and the square root of a nonsquare unit, by Hensel lifting. Choose a lift $\sigma$ of residue Frobenius in $\operatorname{Gal}(K/\mathbb Q_p)$. Then $\sigma^2=1$ and $\sigma(t)^2=t^2$. The points $t^p,\sigma(t)$ both reduce to zero. For $u\in\mathfrak m$ and $j\ge1$ define $u^{[j]}=u^j/j!$. One has
\[
 v_p(u^{[j]})\ \ge\ \frac j2-\frac{j-1}{p-1}
                 \ \ge\ \frac{j+1}{4}.
\]
These powers are integral, converge to zero and satisfy the divided power identities by calculation in $K$. Since $(p^n v)^{[j]}\in p^n R$ for $v\in R$, $j\ge1$, they descend to the nilpotent thickenings $R/p^nR\to k_0$. They coincide with the canonical powers on the image of $pW(k_0)$, where $W(k_0)$ is the ring of Witt vectors.

Apply the smooth lift comparison of \cite[Chapter 7]{bo} to the common special fibre over these thickenings. The base change here can be seen by computing with the lift at $T=0$ over $W(k_0)$ and its extension to $R$. The latter ring is finite free over $W(k_0)$, so the relative de Rham complex on an affine cover computes the base-changed cohomology by flatness. For a smooth proper elliptic curve its first de Rham cohomology is free of rank two, with the Hodge submodule and quotient both locally free of rank one. The degree-two group is also free by the trace map, so reduction modulo $p^n$ commutes with taking the first cohomology. The comparison identifies any two smooth lifts of the special fibre functorially on these same thickenings.

Explicitly let $e$ be a regular local section of the relative cohomology in the coordinate $T$. The crystal identifies its value at the second lift $v=\sigma(t)$ with a vector at the first lift $u=t^p$ by
\[
 e(v)\ \longmapsto\
   \sum_{j\ge0}(v-u)^{[j]}
          \big(\nabla_{\partial/\partial T}^{\,j}e\big)(u).
\]
This is the connection expansion along the divided power diagonal. Its linear coefficient is the connection by definition, and the cocycle law on three lifts gives the $j$th coefficient by iteration, since $\partial_T(T^{[j]})=T^{[j-1]}$. The regular de Rham lattice is stable under this connection on the smooth disc. Thus only finitely many terms contribute modulo each $p^n$ by the valuation bound. Contracting the formula with a horizontal dual section yields exactly its ordinary Taylor formula in $T$. This calculation uses a regular frame before inverting $p$. After passing to $K$ the transport acts also on the fibre vectors given by $f(\nabla_\theta)\eta^2$ at the nonzero arguments in question.

The endomorphism of the good elliptic curve extends to its abelian scheme by the N\'eron mapping property \cite[Chapter IV]{advanced}, including at $p=13$. Its possible inseparability on the special fibre causes no division in this extension. The equality between relative Frobenius followed by the conjugate endomorphism and the endomorphism followed by relative Frobenius is an identity on the special fibre. By functoriality, after the transport just described, it intertwines the two endomorphisms on cohomology over $K$. The eigenvalues $\xi,-\xi$ are distinct in $K$, even at $13$. The middle product of their two lines consequently maps to the corresponding middle product. Let $\gamma$ be the scalar of the scaled inverse pullback on this product in the two frames specified by $f(\nabla_\theta)\eta^2$. It is the same on pairing with either horizontal dual section. Since $z(\sigma(t))=z(t)$, the even solutions and the transport formula give
\[
 \mathcal Y(y,1;(w^p/a)^XT_w f)
       =\gamma\mathcal Y(y,1;z^X f).
\]
Here we used $z'\kappa=Nw^p=w^p/a$ at $T=t$ on the left, and $z=w/a$ on the right. If $\operatorname{rem}_*G_\gamma=l_0+l_1X$, the two initial pairs just constructed give respectively $l_0=0$ and $l_1=0$. This proves $\operatorname{rem}_*G_\gamma=0$.

The constant remainder of $z^Xf$ is $23\bmod p$. Indeed degrees $j\ge2$ have valuations at least $j-1-v_p((j-1)!)>L_j$. For $2\le j\le8$ this follows by counting odd multiples directly and for $j\ge9$ by the displayed bound on $L_j$. Thus $\gamma\in\mathbb Q_p$ by the constant equation. Two successive geometric steps on first cohomology have determinant $p^2$, by the cup product. Their composition preserves the unordered eigenlines, so the multiplier on the middle product is $\pm p^2$. The two conjugate steps have the same scalar on the chosen mixed product since the remainder equation just gave $\gamma\in\mathbb Q_p$. Thus $\gamma^2=c^2/(\pm p^2)$ as in \cite[Lemma 6.1]{multipub}, and $c^6=p^{12}$ yields $\gamma^{12}=p^{12}$.

For $\gamma_0=\epsilon p$ the coefficients of $G_{\gamma_0}$ have valuation at least $j/2$ in degree $j$, using the extra $p$ on the affine term. To compute its division through six digits it suffices to interpolate at $0,\ldots,64$. For $j>64$ both $X^j$ and its monic reduction at these nodes lose at most $L_j$ digits on division, and $j/4-\log_5(2j)>6$. Use samples
\[
 N^i\left(\frac{\sum_{k=pi}^{pi+p-1}w^k f(k)G_k}{G_i}
                          -\gamma_0 w^i f(i)\right)
\]
to precision $6+L_{64}+v_p(64!)$, retaining $v_p(G_i)$ extra digits before cancellation. Newton interpolation loses at most $v_p(64!)$, and division loses $L_{64}$. Write the quotient as $-J_e$ and put $c_e=([X]J_e-(z-1)J_e(0))/p^4$. The output of \texttt{cm.py} is
\[
\begin{array}{c|cccc}
p&\operatorname{rem}_*G_{\gamma_0}\bmod p^6&
 J_e(0)/p^3\bmod p&
 c_e\bmod p&
 [X^j]J_e\bmod p^5\ (j\ge2)\\\hline
5&0&0&2&0\\
13&0&3&2&0
\end{array}
\]
As the constant remainder of $z^X f$ is a unit, $\gamma\equiv\gamma_0\bmod p^6$. Their ratio is a twelfth root congruent to one modulo $p$, hence one by simple-root lifting. Thus $z^XB=-K_aJ_e$ exactly, and $W_*=z^{-X}J_e/p^3$ by telescoping. The table gives the required constant reduction, in agreement with Theorem~\ref{C}.

\subsection{Conclusion of the proof of Theorem~\ref{E}}
For every regular prime $p\ge17$, \S\ref{digit} and \eqref{test} now apply with no hypothesis left over. The finite certificate described in \S\ref{code23} checks \eqref{test} for the entire stated interval. At the four smaller primes use the direct constant digits just obtained. Since the series has constant reduction for all inputs, no division by the possibly nonunit $n^3g_n$ at a fixed precision is needed. This proves Theorem~\ref{E}. \qed

\section{The lift through five digits}\label{five23}
\begin{proof}[Proof of Corollary~\ref{F}]
For each prime the first five of seven rows compute the values $t_a=260R(pa)\bmod p^5$ for $0\le a\le4$. Begin each row at $k=pa$ with $U=V=1$ and $Y=260pa+23$. For each $pa<k<pa+p$ update by
\[
 U'=4(4k-1)(4k-2)(4k-3)U,\quad
 V'=bk^3V,\quad Y'=bk^3Y+(260k+23)U'.
\]
Then $U'/V'$ is the next unweighted quotient and $Y'/V'$ adds exactly its weighted value. The final $Y/V$ equals $t_a$. The other two rows give $H_2^*\bmod p^2$ and $e_2=\sum_{k=1}^{(p-1)/2}(-1)^k/k^2\bmod p$. For each fraction update its numerator by multiplication by $k^2$ and addition of the old denominator times the required sign, then multiply the denominator by $k^2$.

For every row the calculations check $p\mid t_a$ and $p\mid H_2^*$. The formula for $\Phi$ modulo $p^4$ therefore suffices for
\[
 y_a=t_a(1-10p^2H_2^*a^3)b^{(1-p)a}-\epsilon p f(a)
               \equiv B(a)\pmod{p^5}.
\]
Check $p^3\mid y_a$ and set $D(x)=zH(x)$. The first two equations of $\mathcal D V_p=B/p^3$ give, modulo $p^2$,
\[
 w_1=\frac{y_0/p^3}{D(0)},\qquad
 w_2=\frac{y_1/p^3+w_1}{D(1)},\qquad
 V_p(X)=w_1+(w_2-w_1)(X-1).
\]
The denominators are units since $p\ge17$. Check $w_1=w_2\bmod p$ and $144\epsilon w_1=5be_2\bmod p$. Finally check
\[
 y_a=p^3\{D(a)V_p(a+1)-a^3V_p(a)\}\pmod{p^5}
                    \quad (0\le a\le4).
\]
Both sides are polynomials of degree at most four modulo $p^5$ by the coefficient estimates of \S\ref{digit}. The five nodes have pairwise unit differences, so these tests prove the polynomial congruence. Lifting the two coefficients arbitrarily and summing as in \eqref{sum23} proves the finite-precision assertion. No comparison theorem has entered.

In the supplement \texttt{Lifts}, the CUDA calculation \texttt{quartic.cu} stores five base-$p$ digits, reducing after each short multiplication. Since $k<500000$ the largest two-factor multiplier is less than $4\cdot10^{12}$ and a digit product plus carry fits in signed 64 bits. The independent CPU calculation \texttt{host.cpp} uses unsigned 128-bit products with a different grouping of the factors. Even the product $p^5(4k)^2$ is less than $4\cdot10^{37}$. The harmonic sum rows reduce modulo $p^2$ between multiplications. The common checker \texttt{lift.py} uses exact integer arithmetic and compares the list of primes with a separate sieve. Both runs gave $9586$ primes through $99991$, hence $67102$ rows, and the same SHA-256 digest for the normalized records
\begin{center}
\footnotesize\ttfamily 05119606969b7a41c88542226fd3e2d8ae7f1120c10fde70efd3beb9955b0d45
\end{center}
The only zeros of $(w_2-w_1)/p\bmod p$ were $617$ and $27109$.

For these primes \texttt{deep.py} computes twelve samples by the full formula for $\Phi$ in \S\ref{finite23}. The same degree bound at precision $12$ gives degree at most eleven. Interpolate, divide by $\mathcal D$ as in \S\ref{obs23} and check the residual coefficients and all twelve evaluations. The remainder is zero modulo $p^{12}$ and $[X^j]J$ is divisible by $p^{j+3}$. The constant digit passes the same Euler test. Thus $V_p=J/p^3$ proves the assertion for $C_p(n)\le8$. The next coefficients are
\[
\begin{array}{c|rr}
p&[X]J/p^5\bmod p&[X^2]J/p^5\bmod p\\\hline
617&60&225\\
27109&25603&4744
\end{array}
\]

Now use Theorem~\ref{E}. Uniqueness of regular division implies $W_*\equiv V_p\bmod p^2$ coefficientwise from five rows and modulo $p^9$ from twelve. This step avoids any loss depending on $n$. At $7,11$ use the same uniqueness with Theorem~\ref{C}, and at $5,13$ use the guarded calculation of \S\ref{exact23}. A nonzero slope gives a unit times $X$ modulo $p$ for $(W_*(X)-W_*(0))/p$ and therefore a bijective isometry by divided differences and simple-root lifting. In the two exceptional cases $(W_*(X)-W_*(0))/p^2$ reduces to $b_1X+aX^2$ with the pair $(b_1,a)$ in the table. Applying the critical-point and square-root construction from \S\ref{finite23} to this exact restricted series gives the two assertions.
\end{proof}

\section{A rational Eisenstein series in characteristic \texorpdfstring{$p$}{p}}\label{mod23}
\begin{proof}[Proof of Theorem~\ref{G}]
We first identify the period in characteristic zero. Put
\[
 E_2(q)=1-24\sum_{n\ge1}\sigma_1(n)q^n,\qquad
 F=2E_2(q^2)-E_2(q),\qquad
 \Delta(q)=q\prod_{n\ge1}(1-q^n)^{24}.
\]
We use the classical modularity of $\Delta,E_4$, the level-one valence formula and $\Theta E_2=(E_2^2-E_4)/12$ as in \cite{zagier}. Logarithmic differentiation of $v=64\Delta(q^2)/\Delta(q)$ gives
\[
 \Theta\log v=F,\qquad \Theta T=-zF/2,\qquad \Theta z=zTF.
\]
Here $v$ has weight zero on $\Gamma_0(2)=\{(\begin{smallmatrix}a&b\\ c&d\end{smallmatrix})\in\mathrm{SL}_2(\mathbb Z):2\mid c\}$ and no interior zero or pole. It has a simple zero at infinity and a simple pole at the other cusp since the Fricke involution $\rho\mapsto -1/(2\rho)$, with $q=e^{2\pi i\rho}$, sends $v$ to $1/v$. Indeed $\Delta(-1/\rho)=\rho^{12}\Delta(\rho)$ in the upper half-plane, so the ratio transforms to $64\Delta(\rho)/(2^{12}\Delta(2\rho))$. Thus its logarithmic derivative $F$ is holomorphic of weight two, also at the cusps.

We record the two identities
\[
 (1+v)E_4(q)=(1+4v)F^2,\qquad
 (1+v)E_4(q^2)=(1+v/4)F^2 .
\]
Indeed $v=64q+1536q^2+O(q^3)$ and $F=1+24q+24q^2+O(q^3)$. In the first identity both sides start with $1+304q+19056q^2$ and in the second with $1+64q+1776q^2$. A nonzero difference would have weight four, a zero of order at least three at infinity and at worst a simple pole at zero. The product of its three weight-four translates over $\Gamma_0(2)\backslash\mathrm{SL}_2(\mathbb Z)$ would have weight twelve and order at least two at infinity. Indeed the two translates from the width-two cusp each cost at most $1/2$. This contradicts the level-one valence formula. It follows that
\[
 E_4(q)/F^2=(5-3T)/2,\qquad E_4(q^2)/F^2=(5+3T)/8,
 \qquad E=TF^2.
\]

To verify the period equation put $a=E_2/F$, $\partial=\Theta/F$, $l=\theta F/F$, so $\theta=\partial/T$. Differentiating $F$ gives
\[
 12\Theta F=(F+E_2)^2-4E_4(q^2)-E_2^2+E_4(q)
            =F^2(2a+1-3T).
\]
Thus $l=(2a+1-3T)/(12T)$ and
\[
 \partial a=-\frac{a^2+(1-3T)a+(5-3T)/2}{12},
 \qquad \partial T=-z/2 .
\]
Substitute these derivatives in $\theta l$ and eliminate $a$:
\[
 \theta l=-l^2/2+\frac z{T^2}(l/2+3/32),\qquad
 l_2=\frac{\theta^2 F}F=l^2+\theta l.
\]
Differentiating $l_2$ with $\theta(z/T^2)=z/T^4$ now gives
\[
 \theta l_2+l l_2=\frac z{T^2}(3l_2/2+11l/16+3/32).
\]
Since $H(X)=X^3+3X^2/2+11X/16+3/32$, this is $(\theta^3-zH(\theta))F=0$. The change of variable $z=256q+O(q^2)$ is invertible, so comparison of coefficients from the constant term $1$ gives
\[
 F=\sum_{k\ge0}\frac{(4k)!}{k!^4}(z/256)^k .
\]

Reduce now modulo $p$. By the multinomial Lucas identity, the coefficient at $k=pj+i$ is the product of the coefficients at $j,i$ for $0\le i<p$. If $4i\ge p$ both sides vanish by the carry, and otherwise this follows by separating the final digit in the multinomial coefficient. Hence $F=u_0 F^p$ and $u_0=F^{1-p}$. By \S\ref{pair}, $G_{00}=G_{01}=0$ and $G_{11}=-P^p$ with $P=T^2$. Replace $V_1$ by $V_1-h_1 V_0$ in $G_{11}$. Its first two entries are $0,u_0(1+\theta h_1)$, giving
\[
 P u_0^2(1+\theta h_1)^2=P^p,\qquad
 1+\theta h_1=(FT)^{p-1}
\]
where the sign follows from the constant coefficient.

Set $J_*=h_1 A-D_1-h_1^2/2$. The definitions give $\theta A=u_0-1$ and $\theta D_1=u_1-A$. Consequently
\begin{align*}
 \theta J_*&=(1+\theta h_1)(A-h_1),\qquad
 \Theta J_*=(FT)^p(A-h_1),\\
 \Theta^2 J_*&=(FT)^{p+1}\big(u_0-(FT)^{p-1}\big)
              =T^p(E-E^p).
\end{align*}
At powers $q^{pn}$ the coefficients of $E$ equal those at $q^n$ modulo $p$ since $\sigma_3(pn)\equiv\sigma_3(n)$. Thus $\Theta^{p-1}E=E-E^p$. It remains to show that
\[
 \mathcal L=J_*/T^p-\Theta^{p-3}E
\]
vanishes. So far $\Theta^2\mathcal L=0$, which only implies $\Theta\mathcal L=0$ by comparing individual powers.

To rule out the missing powers use a rational recurrence. In the variable $T$ write $u=u_0(1-T^2)$ and let primes denote $d/dT$. Since $dF/F=du/u$ modulo $p$, differentiating $E=TF^2$ gives
\begin{align*}
 R_0&=T,\qquad
 R_{r+1}=-\frac{1-T^2}{2}\left(R_r'+(r+2)\frac{u'}uR_r\right),\\
 \Theta^r E&=F^{r+2}R_r,\qquad
 \mathcal R_p(T)=\Theta^{p-3}E=R_{p-3}/u .
\end{align*}
Thus $\mathcal L$ is rational in $T$. The map to series is injective since $T=1-128q+O(q^2)$. Since $\Theta T\ne0$, $\mathcal L'=0$, and $\mathcal L$ belongs to $\Fp(T^p)$ by the basis $1,T,\ldots,T^{p-1}$ over that field.

Every zero of $u$ has multiplicity at most two. Indeed $u_0$ has degree $\lfloor p/4\rfloor<p$ and satisfies the period equation by \S\ref{pair}. At an ordinary point of the equation a zero of multiplicity $j\ge3$ would have nonzero leading contribution proportional to $j(j-1)(j-2)$. At $z=0$ the value is one. At $z=1$ the lowest term for $(1-z)^j$ has coefficient $-j(j-1)(j-1/2)$ at degree $j-2$ in $1-z$. Thus a zero there is simple in $z$ and double in $T$.

At any finite zero of $u$ the pole order of $R_r$ is at most $r$ by induction, as $u'/u$ has at most simple poles. Thus $\mathcal R_p$ has pole order at most $p-1$. For $J_*/T^p$ the possible finite pole orders are at most four away from zero and at most $p+4$ at zero. At infinity $R_r$ grows at most like $T^{r+1}$ because $u'/u=O(T^{-1})$. Moreover $A,D_1$ have degrees at most $2\lfloor p/4\rfloor,p-1$ in $T$, respectively, and $h_1$ grows at most as $T^{p-1-2\lfloor p/4\rfloor}$. Hence both terms of $\mathcal L$ have pole order less than $p$ there.

All pole orders of $\mathcal L$ must be multiples of $p$. Only an order-$p$ pole at zero is possible, so $\mathcal L=c_0+c_1/T^p$. It is odd in $T$ because $R_0$ is odd and the recurrence switches parity $p-3$ times. Thus $c_0=0$, and $c_1=0$ by evaluation at $T=1$, where both Fourier constant terms vanish. This proves the first identity in \eqref{modular}. For $p\nmid n$ the substitution $d\mapsto n/d$ gives $n^{p-3}\sigma_3(n)=n\sigma_{p-4}(n)$ modulo $p$, while both sides vanish at multiples of $p$. Using $4\cdot2^{p-3}=1\bmod p$ proves the second identity.

Finally the entire expression on the left of \eqref{evaluation} simplifies to $QA-D_1-Q^2/2$ identically. This gives the equivalence by \eqref{test} and the alternating Euler formula. At $T_0$ we have $r_0=0$ and $r_2/r_1=Q$ by Theorems~\ref{B} and~\ref{E}. The last coordinate of the row identity in \S\ref{pair} says $r_2u_0=r_1u_1$, proving the vanishing of the correction whenever $u_0\ne0$.
\end{proof}

The recurrence has a denominator-free version. Write $N_r=u^rR_r$. By the product rule the logarithmic derivative coefficient drops from $r+2$ to $2$, so that
\[
 N_0=T,\qquad N_{r+1}=-(1-T^2)(u N_r'+2u'N_r)/2 .
\]
Thus \eqref{modular} implies the polynomial identity
\[
 2 T^p N_{p-3}=(2A u_1 u-2D_1u^2-u_1^2)u^{p-4}.
\]
This identity admits a finite check on all coefficients, independent of the length chosen for a Fourier expansion.

One can also determine the regularization parameter at a zero of $u_0$ from derivatives alone. Evaluate at $z=-1/324$. If $u_0=0$, then $\theta u_0=0$ by $r_0=0$, and $u_1=0$ by the same row identity. Thus
\[
 V_0=(0,0,\theta^2u_0)^t,\qquad
 V_1=(0,r_1,\theta^2u_1)^t .
\]
The equation $G_{02}=P$ gives $u_2\theta^2u_0=1$. Substitute the second entry $Qr_1-du_2$ of $V_2$ in $G_{12}=0$ and use $r_1^2=1$ to obtain
\[
 Q=\frac{\theta^2u_1+(d-z/(2P))\,r_1}{\theta^2u_0}.
\]
This treats the pole in \eqref{modular} explicitly. The following calculation describes the finite value in both cases.

\subsection{Evaluation without shifted coefficients}
The following local calculation also covers poles. It eliminates $Q,u_1,A,D_1$ from the test. Put $z_0=-1/324$, $P_0^*=1-z_0$ and
\[
 J_*=T^p\mathcal R_p(T),\qquad
 g=u_0 P^{-(p-1)/2}\theta J_*,\qquad
 \delta=\frac12\left(d+\frac{z_0}{2P_0^*}\right).
\]
Both functions are rational in $z$ by parity and $P=1-z$. Use the local parameter $X$ defined to the necessary order by
\[
 z=z_0(1+X+X^2/2+X^3/6+X^4/24).
\]
Write $j_i=[X^i]J_*$ and $g_i^*=[X^i]g$ for local Laurent coefficients. We claim that the left side of \eqref{evaluation} equals
\begin{equation}\label{reg23}
 j_0+g_{-1}^* g_1^*-\delta g_{-1}^*g_0^*
                      -\frac{\delta^2}{2}(g_{-1}^*)^2 .
\end{equation}
This expression uses only $u_0$ and the rational derivative computed by the recurrence for $N_r$.

Indeed $\theta J_*=(1+\theta h_1)(A-h_1)$ and $1+\theta h_1=P^{(p-1)/2}/u_0$, so $g=A-h_1$. When $u_0(z_0)\ne0$ we have $g_{-1}^*=0$ and the statement follows immediately. Otherwise all derivatives in the following expansions are evaluated at $z_0$. The zeros found above give
\[
 u_0=\tfrac12(\theta^2u_0)X^2+\tfrac16(\theta^3u_0)X^3+O(X^4),
 \qquad u_1=r_1 X+\tfrac12(\theta^2u_1)X^2+O(X^3).
\]
The differential equation gives $\theta^3u_0=3z_0\theta^2u_0/(2P_0^*)$. Dividing yields
\[
 h_1=c/X+h_{10}+O(X),\quad c=\frac{2r_1}{\theta^2u_0},\quad
 h_{10}=\frac{\theta^2u_1-(z_0/P_0^*)r_1}{\theta^2u_0}.
\]
The preceding formula for $Q$ says $Q=h_{10}+\delta c$. Hence $g_{-1}^*=-c$ and $A(z_0)-Q=g_0^*+\delta g_{-1}^*$. Taking the constant coefficient of $J_*+g^2/2-(A-Q)^2/2$ proves \eqref{reg23}. The local orders are at worst two and one for $J_*,g$ respectively, so terms of order five or higher in the change of variable cannot affect these coefficients.

In particular the higher-order case requires only a short expansion after cancelling polynomial factors. If $u_0 P^{-(p-1)/2}=v_2 X^2+v_3 X^3+v_4 X^4+O(X^5)$, differentiation gives
\[
 g_{-1}^*=-2j_{-2}v_2,\quad
 g_0^*=-2j_{-2}v_3-j_{-1}v_2,\quad
 g_1^*=-2j_{-2}v_4-j_{-1}v_3.
\]
Here $\theta=(1+O(X^4))d/dX$, so the truncation error first enters $g$ at order three. The script \texttt{eisenstein.py} checks the entire cleared polynomial, the Fourier coefficients through degree $3p$, and \eqref{reg23} for the twenty primes $17\le p\le101$. Eight require the pole calculation at $z_0=-1/324$. The code also tests both companion bases below. The uniform evaluation uses two logarithmic computations below.

\subsection{The two known values in the same normalization}
For the two other pairs in the introduction we now verify that \eqref{reg23} computes $\mathcal J_p(z_0,d)$ as well. The same recurrence and Laurent prescription give
\begin{equation}\label{known23}
 \mathcal J_p(32/81,1/7)=\tfrac{35}{9}\epsilon E_{p-3},
 \qquad
 \mathcal J_p(-1/4,3/20)=8\epsilon E_{p-3}
\end{equation}
for all $p\ge17$. Here are the details of the change of normalization. Use the two rows
\[
\begin{array}{r|rrr}
 b' & A' & C' & c'\\\hline
648 &7&1&-5/72\\
-1024&20&3&1/8
\end{array}
\]
and replace $b,f$ by $b',A'X+C'$ in $g_n,S_b,B$. By \cite[Theorem G]{facpub} and \cite[Corollary C]{multipub}, respectively, the two normalized differences $W(n)$ reduce to $w=b'c'E_{p-3}$ modulo $p$. Put $z_0=256/b'$, $d=C'/A'$. For $a=0,1,2,3$, subtract the two consecutive difference formulas and divide by $g_a$, a unit because $4a<p$. This yields
\[
 B(a)\equiv p^3w(z_0H(a)-a^3)\pmod{p^4}.
\]
The left side has degree at most three modulo $p^4$ by the bounds of \S\ref{digit}. The four samples thus determine the whole polynomial. As in the coefficient comparison there, $r_0=0$, $r_1=\epsilon$, $r_2/r_1=q_p(b')$ and
\[
 (z_0-1)w=A'\epsilon(r_1r_3-r_2^2/2).
\]
By Theorem~\ref{A} and the calculation of \eqref{reg23} the parenthesis is $\mathcal J_p(z_0,d)$. These steps use only the weighted-zero condition, the sign of $r_1$ and the ratio $r_2/r_1$, all just established. Substituting $(256-b')c'/A'$ proves \eqref{known23}. This normalization is also derived without those two inputs in \S\ref{companion23}. Thus the required evaluation is equivalently
\[
 9\mathcal J_p(-1/324,23/260)=25\mathcal J_p(-1/4,3/20)
\]
with no Euler numbers or shifted coefficients on either side.

\section{A genus character and the ordinary evaluation}\label{ordinary}
The proof proceeds through logarithms of values of a rational function at $p$-torsion. Use $i=\sqrt{-1}$ with positive imaginary part and $\mathbb C_p$ for the completed algebraic closure of $\mathbb Q_p$. For an elliptic curve $A$ let $A[n]$ denote the kernel group scheme of multiplication by $n$, with $A[n]^0$ its connected part containing the origin. In the group law we use $[a]P$ for scalar multiplication. We use the same brackets for the divisor of a point when no scalar is present. We normalize the two lattices explicitly. This will also give an identity in characteristic zero at inert primes, where the final ordinary calculation is unavailable.

\subsection{The two CM curves and the level structure}
Let $\xi=i\sqrt{13}$, $\rho_0=\xi$, $\rho_1=(1+\xi)/2$,
$\Lambda_j=\mathbb Z+\rho_j\mathbb Z$ and $A_j=\mathbb C/\Lambda_j$. Write $K=\mathbb Q(\xi)$, $\mathcal O=\mathbb Z[\xi]$, and $\mathfrak a=(2,1+\xi)$. Then
\[
 \Lambda_0=\mathcal O,\quad \Lambda_1=\mathfrak a^{-1},\quad
 \mathfrak a^2=(2),\qquad
 Q_j(a,b)=2^j |a+b\rho_j|^2 .
\]
Thus $Q_0=a^2+13b^2$ and $Q_1=2a^2+2ab+7b^2$. The class number is two. Indeed the Minkowski bound $2\sqrt{52}/\pi<5$ leaves only the ramified prime over two, its principal square and the inert rational prime three, which has norm nine and does not contribute. The ideal $\mathfrak a$ is nonprincipal as $Q_0$ does not represent two.

The marked curve in the modular calculation is $A_1$ with the quotient $A_1\to A_0$ given by multiplication by two. The parameter is
\begin{equation}\label{cmT}
 T(\rho_1)=5\sqrt{13}/18,\qquad z(\rho_1)=-1/324 .
\end{equation}
To see this, the two $j$-invariants on the level-two line are
\[
 j(\rho)=64(1+4v)^3/v,\qquad j(2\rho)=64(4+v)^3/v^2 .
\]

These follow from $j=E_4^3/\Delta$, the identities in \S\ref{mod23} and $E_4^3-E_6^2=1728\Delta$ or, directly, by comparing the poles and constant terms at the two cusps. More explicitly $v=64q(1+24q+300q^2+O(q^3))$ and the Fricke change is $v\mapsto 1/v$. The first proposed rational function has expansion $q^{-1}+744+O(q)$, and its Fricke transform has expansion $q^{-2}+744+O(q)$. These agree with $j(\rho)$ and $j(2\rho)$ at infinity. Since $v$ has a single simple pole it is a coordinate on the compactified line. At $T=5\sqrt{13}/18$ the first invariant is negative and the second positive. They are precisely those of the curves of Lemma~\ref{eigen23} at $\tau=(1+T)/2,(1-T)/2$ respectively, by the formula $64(4-3\tau)^3/(\tau^2(1-\tau))$. Their endomorphism rings equal $\mathcal O$ since they contain this maximal order. Thus they give the two lattice classes above. The principal class has positive $j$ by its product expansion at $q=\exp(-2\pi\sqrt{13})$, so the order of the classes is fixed. The quotient between these two curves is unique up to automorphisms. Indeed a scalar carrying $\Lambda_1$ into $\Lambda_0$ with index two must generate, after multiplication by $\Lambda_1$, the unique index-two ideal of $\mathcal O$. The scalar is therefore $\pm2$. This proves \eqref{cmT}. The two models in Lemma~\ref{eigen23} give good reduction above all $p\ge17$, and the marked quotient has degree prime to $p$.

\subsection{A weighted logarithm}
Fix $p\ge17$ and embeddings of the algebraic numbers into $\mathbb C$ and $\mathbb C_p$. Write $\omega$ for the character on $\Fp^\times$ lifting each residue to its Teichm\"uller representative at the chosen $p$-adic place, extended by zero.

For a short Weierstrass model choose $f=1/y$. Up to a scalar it is characterized by
\[
 \operatorname{div}(f)=4[0]-\sum_{R\in A[2]}[R] .
\]
On each $A_j$, use the corresponding $f_j$. Define
\[
 S_j^{\log}=\sum_{a,b\bmod p}'\omega(Q_j(a,b))
   \log_p f_j((a+b\rho_j)/p),\qquad
 d_2=4-\omega(2)^{-2},
\]
where the prime omits $(0,0)$. The weights sum to zero since scaling both variables by two multiplies the weight by $\omega(2)^2\ne1$. Consequently the choice of scalar drops out. The function $f$ corresponds to a smoothed elliptic unit, but only its divisor will be used. The logarithm vanishes on roots of unity and takes the value zero on $p$.

Put $\psi=\chi_{-4}\omega$, $\lambda=\chi_{13}\omega$, with quadratic Dirichlet characters of the indicated fundamental discriminants. Write $B_{1,\lambda}=\sum_{a=1}^{13p}a\lambda(a)/(13p)$. For compatible roots $\zeta_m=e^{2\pi i/m}$ define
\[
 C_\psi=\sum_{u\in(\mathbb Z/4p)^\times}
                  \psi(u)\log_p(1-\zeta_{4p}^u).
\]
We claim the exact identity
\begin{equation}\label{genus}
 S_0^{\log}-S_1^{\log}=-\tfrac12 d_2 B_{1,\lambda} C_\psi.
\end{equation}

In this subsection $L(\chi,s)=\sum_{n\ge1}\chi(n)n^{-s}$ and $L_K(\chi,s)=\sum_{\mathfrak b}\chi(\mathfrak b)\mathrm N(\mathfrak b)^{-s}$ for $\operatorname{Re}s>1$, where $\mathfrak b$ runs through nonzero integral ideals and $\mathrm N$ denotes absolute norm. We continue these functions to $s=0$ by the lattice and Hurwitz calculations below. Let $\eta$ be the nontrivial ideal class character of $K$. Comparing Euler factors gives
\begin{equation}\label{Lgen}
 L_K(\eta\cdot(\omega\circ\mathrm N),s)=L(\psi,s)L(\lambda,s).
\end{equation}
For an odd split prime $\ell\ne13,p$, its ideal is principal if represented by $Q_0$, in which case $\ell\equiv1\bmod4$. In the other class it is represented by $Q_1$, with $b$ odd, giving $\ell\equiv3\bmod4$.

Indeed every ideal in class $j$ is $(x)\mathfrak a^j$ with $x\in\Lambda_j$, counted twice by the two units. Thus for split primes both characters agree with $\eta$ before twisting. At inert primes the two quadratic signs are opposite and the ideal $(\ell)$ has norm $\ell^2$. The primes at $2,13$ have signs $-1,+1$ respectively since $(\xi)$ is principal. At $p$ all local factors are one.

Here is the logarithmic calculation, including its normalization. For a lattice $\Lambda$ and $u\notin\Lambda$ let
\[
 Z(s,u)=\sum_{x\in\Lambda}|x+u|^{-2s}.
\]
It has value zero at $s=0$ and residue $\pi/\operatorname{area}(\Lambda)$ at one. Indeed split the integral of
$t^{s-1}\sum_x e^{-t|x+u|^2}$ at one and apply Poisson summation on the small interval. The zero frequency gives the term $\pi/(t\operatorname{area}(\Lambda))$. It alone produces a pole before division by $\Gamma(s)$. The remaining terms are exponentially small at zero with all $u$-derivatives. On the large interval the sum decays exponentially locally away from the lattice. Consequently
\[
 \Delta_u Z(s,u)=4s^2 Z(1+s,u),\qquad
 \Delta_u Z'(0,u)=4\pi/\operatorname{area}(\Lambda)
\]
where the prime differentiates in $s$. Near zero $Z'(0,u)=-2\log|u|+O(1)$ by separating the term at zero. Therefore
\[
 4Z'(0,u)-Z'(0,2u)=-2\log|f(u)|+\text{constant}.
\]
Both sides are harmonic off the two-torsion, with the same logarithmic singularities by the displayed divisor. Their difference extends to a harmonic function on the compact torus.

Write $Z_j$ for $Z$ with lattice $\Lambda_j$. Group the ideal series in \eqref{Lgen} by lattice and residue class. It becomes
\[
 \frac12\sum_{j=0}^1(-1)^j(2^jp^2)^{-s}
 \sum_{a,b\bmod p}'\omega(Q_j(a,b))Z_j(s,(a+b\rho_j)/p).
\]

Differentiate at zero. The prefactors make no derivative contribution since $Z_j(0,u)=0$. The substitution $u\mapsto2u$ contributes $\omega(2)^{-2}$ in the weighted sum. Hence $d_2 L_K'(0)$ is the negative difference of the two weighted sums of $\log|f_j|$, with the character in \eqref{Lgen} understood. Also $L(\lambda,0)=-B_{1,\lambda}$, $L(\psi,0)=0$ and
\[
 L'(\psi,0)=-\tfrac12\sum_{u\bmod4p}^{\times}\psi(u)
                  \log|1-\zeta_{4p}^u| .
\]
For these formulas use $\zeta(0,x)=1/2-x$, $\zeta'(0,x)=\log\Gamma(x)-\tfrac12\log(2\pi)$ for the Hurwitz zeta function \cite[\S25.11]{dlmf} and pair $x,1-x$ by the reflection formula since $\psi$ is even. This proves the complex logarithmic version of \eqref{genus}.

The logarithms here are of positive algebraic numbers. Indeed the models are algebraic and the arguments are torsion points. To transfer the relation without a choice of transcendental periods, repeat the complex calculation with $\omega$ replaced by $\sigma\circ\omega$ for every embedding $\sigma$ of $L=\mathbb Q(\mu_{p-1})$. The parity and faithfulness are unchanged, and $(\sigma\circ\omega)(2)^2\ne1$. The positive algebraic arguments of the real logarithms remain fixed. Every coefficient of the relation, including $B_{1,\lambda}$ and $d_2$, is transformed by $\sigma$. Multiply the transformed relations by $\sigma(b)$ and sum over $\sigma$, taking $b$ successively in a trace-dual basis of $L/\mathbb Q$. This yields the rational coefficient relations in each coordinate. Clearing denominators gives multiplicative identities of positive algebraic numbers, to which $\log_p$ applies. Recombining in the given $p$-adic embedding proves the relation for the $p$-adic logarithms of the absolute values.

Write $y^c$ for complex conjugation. The logarithm of $|y|$ transfers as $(\log_p y+\log_p y^c)/2$. The two lattices are conjugation-stable. Conjugation thus permutes the points preserving $Q_j$ and changes $f_j$ by at most a constant factor after identifying the conjugate curve, by its divisor. In the lattice with $\rho_0=\xi$ this permutation takes $(a,b)$ to $(a,-b)$, and with $\rho_1=(1+\xi)/2$ it takes $(a,b)$ to $(a+b,-b)$. In each case the constant drops out and the two logarithms give the same weighted sum. For the circular terms use the evenness of $\psi$. This proves \eqref{genus} for all primes under consideration.

\subsection{Extracting a derivative from the logarithm}
Let $\pi=\zeta_p-1$, $G=\sum_{a=1}^{p-1}\omega(a)\zeta_p^a$ and use an overline for residue in $\overline{\Fp}$.

For $h(1+t)$ a unit power series over the integers of a finite extension of $\mathbb Q_p$ we have, with $\partial=w\,d/dw$,
\begin{equation}\label{jet}
 \overline{G^{-1}\sum_{a=1}^{p-1}\omega(a)\log_p h(\zeta_p^a)}
       =\overline{\partial^{p-2}\log h(1)}.
\end{equation}
The right side means evaluation after logarithmic differentiation. To prove it put $r=p-2$. The sum of $\omega(a)a^j$ is zero modulo $p$ for $0\le j<r$, and is $-1$ modulo $p$ for $j=r$. Expanding $(1+\pi)^a$ gives $G/\pi^r\equiv-1/r!$ in the residue field. In detail, $\binom aj$ has leading coefficient $1/j!$ as a polynomial in $a$ for $0\le j\le r$. For $0\le j<r$ the sums $\sum_a\omega(a)\binom aj$ are divisible by $p$, since after reduction the powers of $a$ range from $1$ to $j+1<p-1$. For $j=r$ only $a^{p-1}/r!$ survives the summation. Consequently $v_p(G)=r/(p-1)$. For a polynomial $H(w)$ with integral coefficients, expansion of $H((1+\pi)^a)$ through degree $r$ has coefficient of $\pi^j$ a polynomial in $a$ of degree at most $j$ with leading coefficient $\partial^j H(1)/j!$ at degree $j$. This follows on taking $H=w^l$. Lower powers of $a$ cost at least $v_\pi(p)=p-1$, so the formula with $H$ in place of $\log_p h$ follows by dividing by $G$.

For the logarithm the coefficient at degree $n>0$ has the form $c_n/n$ with $c_n$ integral by differentiation. For $n\ge p-1$ all contributions have valuation $n/(p-1)-v_p(n)>r/(p-1)$ or higher, except possibly at $n=p$. For this bound, if $p\nmid n$ use $n\ge p-1$. For $v_p(n)=1$ and $n>p$ use $n\ge2p$. For $v_p(n)=a\ge2$, $n/(p-1)-a\ge p^a/(p-1)-a>1$. At the sampled roots the exceptional term $n=p$ uses
\[
 t^p/p=-\sum_{j=1}^{p-1}\binom pj t^j/p
 \equiv-\sum_{j=1}^{p-1}(-1)^{j-1}t^j/j\pmod p
\]
as a replacement polynomial on the right. Its derivative of order $r$ in $\partial$ vanishes at one modulo $p$ since it agrees there through order $r$ with $-\log w$ and $r>1$. This proves \eqref{jet}, including integrality before reduction.

We next evaluate the two factors in \eqref{genus}. For $a=1,\ldots,p-1$ group the integers $x=a+pk$ with $0\le k<13$. The terms involving only $a$ vanish in the sum against $\chi_{13}(x)$. Thus $B_{1,\lambda}$ is integral and
\[
 B_{1,\lambda}\equiv
 \frac1{13}\sum_{a,k}\chi_{13}(x)ak
 \equiv\frac1{26p}\sum_{a,k}\chi_{13}(x)x^2
 \equiv\frac1{26}\sum_{b=1}^{13}\chi_{13}(b)b^2=2\pmod p .
\]
For the third step restore the multiples of $p$, which cost a multiple of $p$ after division. Sum instead over $x=b+13j$, $0\le j<p$, using $\sum\chi_{13}(b)=\sum b\chi_{13}(b)=0$. For the last equality the quadratic residues are $1,3,4,9,10,12$.

In $C_\psi$ write $u=4a+pc$ with $c=\pm1$ and $a\bmod p$ nonzero. The weight is $\epsilon c\,\omega(4)\omega(a)$. Apply \eqref{jet} to $1-i^cw$. For $r=p-2$,
\[
 \sum_{c=\pm1}c\,\partial^r\log(1-i^cw)\big|_{w=1}
 =-\left(\frac{d}{dt}\right)^{p-3}
     \frac{2i e^t}{1+e^{2t}}\bigg|_{t=0}=-iE_{p-3}.
\]
Combining this with \eqref{genus} gives
\begin{equation}\label{logvalue}
 \overline{(S_0^{\log}-S_1^{\log})/G}
    =4\overline{d_2}\epsilon\, i E_{p-3}.
\end{equation}
The right side uses the fixed reduction of $i$. No splitting assumption has yet been used.

\subsection{The ordinary torsion invariant}
For an ordinary elliptic curve $A$ over an algebraically closed field of characteristic $p$ choose an identification $P:\mu_p\to A[p]^0$ and a generator $B$ of the geometric $p$-torsion with $e_p(P(w),B)=w$. Fix the pairing convention with value $\zeta_p$ on the ordered complex basis $1/p,\rho/p$, equivalently on $\zeta_p,q^{1/p}$ in Tate uniformization. Indeed the exponential map identifies the two ordered pairs over the punctured complex disc. The pairing identity there is an identity of Tate series and extends to the group schemes by flatness. If using the inverse convention for the Weil pairing, invert it throughout. Use
\[
 W(A)=\sum_{b=1}^{p-1} b\,
 \partial^{p-2}\log f(P(w)+bB)\big|_{w=1}.
\]
When the argument is a curve, $W(A)$ denotes this torsion invariant here and in the next two sections. The argument $n$ in $W(n)$ always denotes a positive integer. Each argument stays off the divisor of $f$, and the logarithmic derivative uses only $\Bbbk[w]/(w-1)^p$ over the base field $\Bbbk$. In particular $\partial$ is well-defined on this ring. Replacing $P(w)$ by $P(w^a)$ multiplies the derivative by $a^{p-2}=a^{-1}$. The necessary change $B\mapsto a^{-1}B$ multiplies the weighted sum by $a$. Thus $W$ is independent of all choices. For ordinary $A$ it is regular after passage to the perfect closure. Indeed the connected subgroup is of multiplicative type by ordinarity, and after taking a $p$th root of the base parameters the quotient by that subgroup has its \'etale points lifted by inverse relative Frobenius. Locally in the \'etale topology choose a generator of the \'etale kernel of Verschiebung and use the dual pairing for $P$. The construction uses only unit inversions at the nonzero points. Equivalently one may work over the perfection of an ordinary deformation ring with these two generators, where the same argument gives compatibility with specialization. We use here the standard connected and \'etale descriptions of ordinary $p$-torsion and Tate uniformization \cite{katzmazur,advanced}.

On the Tate curve put $X=q^{1/p}$, $P(w)=w$, $B=X$ in multiplicative coordinates.

For $L(x)=(1-x)\prod_{n\ge1}(1-q^nx)(1-q^n/x)$ one has
\[
 f(x)=\mathrm{const}\cdot x^{-1}L(x)^4/L(x^2).
\]
Indeed $L(qx)=-x^{-1}L(x)$ proves periodicity of the expression, and the divisors agree. The monomial factor contributes nothing after two derivatives. Inserting $x=wX^b$, the terms of $L$ have exponents $pn+b$ for $n\ge0$ and $pn-b$ for $n\ge1$ in $X$, the latter with $w^{-1}$. The latter sign is reversed by the odd derivative $p-2$. Since $\partial^{p-2}\log(1-wY)|_{w=1}=-\sum_{d\ge1}d^{p-3}Y^d$, each positive exponent $a$ prime to $p$ occurs twice, with total weight $2a$. Hence
\[
 \sum_{b=1}^{p-1} b\,\partial^{p-2}\log L(wX^b)|_{w=1}
 =-2\sum_{a,d\ge1}a d^{p-3} X^{ad}
 =-2\sum_{n\ge1} n\sigma_{p-4}(n)X^n .
\]
For $L(x^2)$ replace $2b$ by its residue modulo $p$ using the functional equation, again dropping monomials. This contributes a factor $2^{p-2}/2=1/4$. Therefore the displayed series is multiplied by $\overline{d_2}=4-1/4$ for the calculation of $W$. In particular, writing $\Sigma(q)=\sum_{n\ge1}n\sigma_{p-4}(n)q^n$, we obtain $W(A)=-2\overline{d_2}\Sigma(X)$ and $W(A)^p=-2\overline{d_2}\Sigma(q)$.

For a marked subgroup $C$ of order two, quotient by $\{\pm1\}$ in the Tate coordinate changes $q$ to $q^2$. Taking $p$th powers and using Theorem~\ref{G} proves
\begin{equation}\label{ordinaryR}
 \big(W(A/C)-W(A)\big)^p=-\frac{\overline{d_2}}{40}\mathcal R_p(T).
\end{equation}

For precision on this step, the functions belong to the perfect closure of the function field of the level-two line, since changing a generator leaves $W$ fixed. The Tate parameter gives an injective expansion there since $T=1-128q+\cdots$ is nonconstant. This proves the identity on the ordinary locus wherever the displayed rational expression is regular. One may take a finer auxiliary level prime to $2p$ to compute locally on a universal elliptic curve and then forget it, since no choice of auxiliary level enters $W$.

\subsection{Specialization at split primes}
\begin{proof}[Proof of Theorem~\ref{H}]
Suppose $(-13/p)=1$. The endomorphism $\xi$ on each $p$-divisible group has two distinct roots $\pm \xi\in\Zp$, giving a decomposition by its idempotents. Each summand has height one by the action on the characteristic-zero Tate module. The one on which $\xi$ acts by the chosen root $\xi$ is the connected summand since on the tangent line the action is multiplication by $\xi$. The other is \'etale. In particular both curves have ordinary reduction. This argument may be made over a finite extension on which the curves and their endomorphisms are defined, using the extension property of good reduction and the height-one connected and \'etale classification.

We check that Theorem~\ref{G} has no pole at this specialization. For $Y^2=X(X^2+X+\tau/4)$ the Hasse invariant, up to a unit, is the coefficient at $X^{p-1}$ of the right side raised to $h=(p-1)/2$ \cite{silverman}. It equals
\[
 H_0(\tau)=\sum_{k=0}^{\lfloor p/4\rfloor}
 \binom h{2k}\binom{2k}k(\tau/4)^k .
\]
Modulo $p$ this is the truncation of $\vphantom{F}{}_2F_1(1/4,3/4;1;\tau)$ by comparing successive ratios.

In characteristic zero that series $y$ satisfies
\[
 \tau(1-\tau)y''+(1-2\tau)y'-3y/16=0.
\]
Putting $z=4\tau(1-\tau)$ gives $\theta^2 y=z(\theta y/2+3y/64)/(1-z)$. Thus $\theta(y^2)/y^2$ satisfies the Riccati equation for $l$ in \S\ref{mod23}. By uniqueness at zero $y^2=F(z)$. Through degree $2\lfloor p/4\rfloor<p$ both series reduce termwise, with the terms beyond $\lfloor p/4\rfloor$ in $y$ and in $F$ vanishing in this range. This proves the polynomial identity $H_0(\tau)^2=u_0(4\tau(1-\tau))$ and the required nonvanishing.

Choose an ordered basis $P_0,B$ of $p$-torsion, with $P_0$ in the connected summand, $B$ in the other, and determinant one relative to $1/p,\rho_j/p$. Extend to an identification $P:\mu_p\to A_j[p]^0$ by $P(\zeta_p)=P_0$ using the perfect pairing with $B$. Write $r$ for the reduction of $\xi$. On column vectors of coordinates in the original basis,
\[
 Q_j(v)=\det(v,\xi v).
\]
Indeed $\det(v,\xi v)$ equals $|\lambda|^2\sqrt{13}/\operatorname{Im}(\rho_j)$ for $\lambda=a+b\rho_j$. Hence
\[
 Q_j(aP_0+bB)=-2r ab\quad\text{in }\Fp.
\]
The same sign holds in both classes. This is why the connected eigenspace is placed first.

The two coordinate axes have zero weight in this new basis. Off them the weight factors as $\omega(-2r)\omega(a)\omega(b)$, since a Teichm\"uller lift is multiplicative. For each nonzero $b$, $f_j(P(w)+bB)$ is a unit on $\mu_p$ over an integer extension after scaling $f_j$ on a good model. It lifts to an integral unit power series in $w-1$, since the coordinate ring of $\mu_p$ is the quotient by $w^p-1$. Its reduced derivatives through order $p-2$ are independent of the lift. Applying \eqref{jet} now gives
\[
 \overline{S_j^{\log}/G}=-2r\, W(\overline A_j).
\]
Write $T_0=5\sqrt{13}/18$ also for its reduction. By \eqref{ordinaryR}, the residue of the difference of the two sums divided by $G$ is
\[
 \frac{r\overline{d_2}}{20}\,
 \frac{\mathcal J_p(-1/324,23/260)}{T_0}.
\]
Indeed $\mathcal R_p(T_0)=\mathcal J_p/T_0^p$ by Theorem~\ref{G} at this ordinary point, and $\mathcal J_p\in\Fp$. Comparing with \eqref{logvalue}, cancelling the unit $\overline{d_2}$, and using $r=i\sqrt{13}$ yields
\[
 \mathcal J_p(-1/324,23/260)
   =80\,\frac{i T_0}{r}\epsilon E_{p-3}
   =\frac{200}{9}\epsilon E_{p-3}.
\]
For the comparison with the companion value use \eqref{known23}, or the separate computation of \S\ref{companion23}. Theorems~\ref{B} and~\ref{E} give Sun's (2.26) at every multiplier.
\end{proof}

\section{The supersingular evaluation}\label{inert}
We now assume $p\ge17$ and $(-13/p)=-1$. In particular $p\ne17$, since $-13\equiv4\bmod17$. Write $k=\overline{\Fp}$, $r=\overline\xi$, so $r^p=-r$. Both CM curves have supersingular reduction. Indeed in the ordinary case the embedding of the unramified quadratic ring $\mathcal O\otimes\Zp$ into the endomorphisms would act on the height-one \'etale part through $\Zp$, which has no square root of $-13$. The Hasse calculation of \S\ref{ordinary} thus gives $u_0(z_0)=0$ for $z_0=-1/324$. The goal is to recover the regularized value from \eqref{logvalue}. All formal changes of parameter below take place at this point.

\subsection{A coordinate for the constant term}
Retain $X$ of \S\ref{mod23}, so $\theta=(1+O(X^4))d/dX$, extending the indicated polynomial to a formal parameter. Put
\[
 w=(h_1+X-Q)^{-1},\qquad Q=q_p(-82944)\bmod p .
\]
By the expansion at \eqref{reg23}, $w$ has a simple zero. Moreover $\theta A=u_0-1$, with $u_0=O(X^2)$, gives $A+X-Q=A(z_0)-Q+O(w^3)$. Therefore
\[
 g=A-h_1=A(z_0)-Q-w^{-1}+O(w^3).
\]
The constant term in $w$ of $g^2-(A-Q)^2$ vanishes. Since $T^p=T_0^p+O(w^p)$, we obtain
\begin{equation}\label{finitepart}
 \mathcal J_p(-1/324,23/260)=T_0^p [w^0]\mathcal R_p(T).
\end{equation}
This step uses the exact correction in \eqref{evaluation}. Taking an arbitrary constant term in the old coordinate $X$ would in general give a different answer.

We need an intrinsic property of the cubic jet of $w$. Use the two level-two families $A_1(X),A_0(X)$ with the two choices $\tau=(1+T)/2,(1-T)/2$ of \S\ref{exact23}. The quotient is the marked degree-two isogeny. One can see this directly by taking the quotient by $(0,0)$ in $Y^2=x_0^3+x_0^2+\tau x_0/4$. The quotient has coefficients $-2,1-\tau$ in degrees two and one by the elementary two-isogeny formula, and rescaling the abscissa by $-2$ gives the opposite sheet. The deformation parameter is a coordinate for a curve with a marked nonzero two-torsion point. Indeed near the given models one translates the point to zero and scales the unit quadratic coefficient to one. The remaining coefficient $\tau/4$ determines the model up to sign of $Y$. As $T_0,z_0$ are units, $X$ is also a coordinate. Above $p$, a possibly larger automorphism group of the unmarked curve does not affect this description.

For either curve let $A_j(X)$ denote its deformation with this fixed marked point, and let $A_j(0)$ denote the reduced curve. We work with de Rham cohomology over $k[[X]]/(X^4)$, where $k=\overline{\Fp}$. Horizontality of a frame to this order means that its covariant derivative vanishes modulo $X^3$. In the horizontal frame with initial vectors $\eta,\nu$ from Lemma~\ref{eigen23}, the projective coordinate of the varying differential line, taken as the $\nu$ coefficient divided by the $\eta$ coefficient, is a nonzero constant times $w$ modulo $X^4$. Here a horizontal frame is only needed to third order. Construct it by solving the connection equation recursively, dividing by $1,2,3$. To verify the assertion, the two coefficients of the differential $\eta(X)$ in this frame satisfy
\begin{equation}\label{periodODE}
 \theta^2 y=\frac{z}{1-z}\left(\frac{\theta y}{2}+\frac{3y}{64}\right)
\end{equation}
to the relevant orders.

Indeed the operator $\tau(1-\tau)\partial_\tau^2+(1-2\tau)\partial_\tau-3/16$ on $dx_0/Y$, differentiating at fixed $x_0$, gives the exact differential of
\[
 \frac{x_0^2(\tau+12x_0^2+16x_0+4)}{32Y^3}.
\]
This can be checked in characteristic zero and reduced via the good de Rham model. Substitution gives \eqref{periodODE}. The initial values and first derivatives for the two coefficients are $(1,-d/2)$ and $(0,1)$, respectively, with $d=23/260$.

Now $H_0=H_0(\tau)$ solves \eqref{periodODE}, by the coefficient recurrence for the polynomial of \S\ref{ordinary}. Since $H_0^2=u_0$, its zero is simple. A second solution to the necessary order is $H_0(h_1+X-Q)$. Indeed their $\theta$-Wronskian is
\[
 H_0^2(\theta h_1+\theta X)=P^{(p-1)/2}+O(X^6),\qquad P=1-z ,
\]
whose logarithmic derivative is $z/(2P)+O(X^5)$. Subtract the equation for the first solution multiplied by the second from that for the second multiplied by the first. The resulting error is $O(X^5)$ before dividing by $H_0$, hence $O(X^4)$ after division. This suffices for the cubic jet. From the expansions above,
\[
 H_0=\kappa X\left(1+\frac{z_0 X}{4(1-z_0)}+O(X^2)\right),
 \qquad h_1+X-Q=c/X-\delta c+O(X)
\]
with $\kappa c\ne0$. Thus the second solution has initial logarithmic derivative $z_0/(4(1-z_0))-\delta=-d/2$. This proves the asserted projective description on both sheets.

In the preceding argument the local $X$ is defined to order four and is independent of the choice of sheet. Since the two initial coefficient functions of $\eta(X)$ are respectively $H_0(h_1+X-Q)/(\kappa c)$ and $H_0/\kappa$ to this order, their ratio in the order second over first is $c\,w$ modulo $X^4$. Here $\kappa$ is the leading coefficient in $H_0$ and $c$ is the residue of $h_1$ in the variable $X$. Both constants are nonzero. The inverse of the first coefficient is a regular power series.

Let $\alpha=2+\xi$. The isogeny of degree $17$ given by $\alpha$ on each special fibre deforms by lifting its kernel and taking the quotient, since this kernel is finite \'etale. Mark the image of the order-two subgroup, which equals the original marking in the special fibre since $\alpha$ is a unit modulo $\mathfrak a$. Normalize the quotient model as above, choosing the sign of the normalizing square root so that the central quotient map is $[\alpha]$. The lift with that sign exists uniquely since two is invertible. This defines a change $X\mapsto X'$ fixing zero. In the horizontal frames the pullback is constant modulo $X^4$ by functoriality of the Gauss--Manin connection. At zero its two diagonal entries are $a=2+r$ and $\bar a=2-r$ by Lemma~\ref{eigen23}. We use $\bar a$ here for the conjugate $a^p$ in $\mathbb F_{p^2}$. Thus
\begin{equation}\label{CMsub}
 w(X')=\lambda_* w(X)+O(w^4),\qquad
 \lambda_*=a/\bar a,\qquad \lambda_*^2\ne1 .
\end{equation}
Indeed pulling back the line of ordinate $w(X')$ multiplies its ordinate by $\bar a/a$. The same argument applies to the other sheet since the degree-two and degree-seventeen isogenies commute on the special fibre and the prime-to-$p$ kernels lift uniquely. For the lifting argument one uses finite \'etale invariance over nilpotent thickenings (or Hensel lifting over the complete base) and the quotient of an elliptic curve by a finite subgroup \cite{katzmazur}. For functoriality of the connection use \cite{katzoda}. Only the jet is asserted here, so horizontal power series of unbounded degree in characteristic $p$ are unnecessary.

\subsection{A coordinate for the formal group}
Fix one of the two CM models and work over the Witt ring $W(k)$ in mixed characteristic. The algebraic models and all CM endomorphisms required here have good unramified models. Indeed the coefficients and the endomorphism of \S\ref{exact23} lie in unramified extensions at the primes in question, and endomorphisms extend by good reduction. We recall the formal group details to specify the coordinates and valuations used below. The action of $\mathcal O$ extends to $\mathcal O\otimes\Zp$ on the formal group by $p$-adic continuity. To see continuity coefficientwise use the characteristic-zero formal logarithm and exponential in each fixed degree, together with completeness and integrality of the original endomorphisms.

Write $N=p^2-1$, $m=(p+1)(p-2)=N-(p+1)$ and $s=p-2$. Choose a formal parameter $t$ linearizing the action of $\mu_N\subset(\mathcal O\otimes\Zp)^\times$. Indeed for any initial parameter $t'$ take
\[
 t=N^{-1}\sum_{\gamma\in\mu_N}\gamma^{-1}[\gamma]^*t'.
\]
The linear coefficient is unchanged, and $t([\gamma]U)=\gamma t(U)$. Normalize the invariant derivation $D$ to be $d/dt$ at zero. In this parameter
\[
 D=(1+O(t^N))d/dt,\qquad [p](t)=pt+d_0 t^{p^2}+\cdots,\quad d_0\in W(k)^\times .
\]
The degree gaps follow by equivariance, and the unit follows from height two. More generally every unit endomorphism acts linearly up to terms of degree at least $p^2$. These assertions also hold on reducing modulo $p$, with the linear term of $[p]$ now zero.
Scale the rational function $f$ so that
\[
 f(t)=t^3 L(t),\quad L(t)\in 1+t W(k)[[t]],\qquad
 c_m=[t^m]\log L(t).
\]
Here $c_m$ is integral since $p\nmid m$. It is useful to record
\begin{equation}\label{topjet}
 [t^{p(p-2)}]D^s\log f=c_m\pmod p .
\end{equation}
In fact $D^s\log f$ means $D^{s-1}(Df/f)$ and has pole order at most $s$. Replacing the derivation by $d/dt$ causes an error of order at least $N-s>p(p-2)$. The contribution from $\log L$ is $m(m-1)\cdots(m-s+1)c_m$, whose multiplier reduces to $(p-2)!=1$ since $m\equiv-2\bmod p$. The logarithmic singularity contributes only a negative power.

Let $R=k[x,y]/(x^{p^2},y^{p^2})$ be the ring of $A[p]\times A[p]$ on the special fibre with local parameters $x,y$. In this ring the Weil pairing has the form
\begin{equation}\label{leadWeil}
 e_p(x,y)=1+\beta(x y^p-x^p y)+\text{terms of higher total degree},
 \qquad \beta\in k^\times.
\end{equation}
To prove this, take the first nonconstant homogeneous part, which exists by the perfect pairing. Biadditivity makes this first part additive in each variable for the additive group law, since the formal group law begins with addition. The only allowed positive exponents below $p^2$ are $1,p$. Indeed a non-$p$-power gives a nonzero intermediate binomial coefficient modulo $p$ and neither exponent in that term is truncated. Alternation rules out the two diagonal possibilities, proving \eqref{leadWeil}. The coefficient $\beta$ depends on $t$ and on the pairing convention.

The following sign calculation is useful for an independent check. It applies to any supersingular short Weierstrass equation in the indicated coordinates. The cubic-jet argument below works with the pairing itself and does not require a separate choice of a root of unity.

\begin{lemma}[The first term of the pairing]\label{signWeil}
Write $x=b^{-2}$, $y=b^{-3}\sqrt{A_b}$, $A_b=1+P_0 b^4+Z b^6$, with the square root of constant term one. Here $b$ is a local variable. If $t=b+O(b^2)$, then in the convention of \S\ref{ordinary},
\[
 \beta=-[b^{p+1}]\,A_b^{-1/2}
      =-[b^{p+1}]\,A_b^{(p-1)/2}.
\]
\end{lemma}
\begin{proof}
For $P,Q$ in the $p$-torsion choose functions $F_P,F_Q$ of divisors $p[P]-p[0]$ and $p[Q]-p[0]$. Write the divisor formula for the Weil pairing with a translated auxiliary point $S$ as
\[
 e_p(P,Q)=\frac{F_P(S+Q)}{F_P(S)}\,
                \frac{F_Q(-S)}{F_Q(P-S)} .
\]
We check the orientation. On the Tate curve take $P=\zeta_p$, $Q=q^{1/p}$ and write $x$ for the multiplicative coordinate of $S$. With $L$ as in \S\ref{ordinary}, take
\[
 F_P(x)=\big(L(x/P)/L(x)\big)^p,\qquad
 F_Q(x)=x^{-1}\big(L(x/Q)/L(x)\big)^p .
\]
The factors under $x\mapsto qx$ cancel by $P^p=1$, $Q^p=q$. Since $L(1/x)=-L(x)/x$, the ratio $F_Q(P/x)/F_Q(1/x)$ equals $P^{-1}F_P(xQ)/F_P(x)$. The displayed pairing formula therefore returns $P$, as required.

For clarity this formula also works on the infinitesimal neighbourhood of the zero pair. Over the local base of the universal pair on the lifted finite flat group scheme, the divisor $p[Q]-p[0]$ has trivial class in the relative Picard group since $[p]Q=0$. A line bundle from the base is trivial on that local base, so a rational function with this divisor exists, uniquely up to a unit on the base. The same holds for $P$. Choose $S$ away from the origin on reduction to avoid the two divisors in the evaluations. The ratios are units, independent of the choices of scalar. Equality with the Weil pairing on the generic fibre extends by flatness, so it remains valid after base change to the following infinitesimal points. This also follows directly from the translated-divisor construction of the pairing.

Take $b(P)=u$, $b(Q)=v$ over $k[u,v]/(u^2,v^{p+1})$. These are torsion points since $[p]$ has order $p^2$. For $P$ the divisor above is zero, since $(b-u)^p=b^p$, so $F_P$ can be taken constant. For $Q$ the local equation of the divisor at the origin is
\[
 (b-v)^p/b^p=1-v^p b^{-p}.
\]
Modulo $v^p$ the function $F_Q$ is a unit on the whole curve and thus constant. After scaling one has $F_Q=1+v^p G$ with $G$ rational on the special curve, regular away from the origin and equal there in Laurent expansion to $-b^{-p}+O(1)$. Thus $dG$ is a holomorphic differential, necessarily invariant. If $D$ is the derivation dual to the differential $db/\sqrt{A_b}$, the pairing formula gives $1-uv^p DG(-S)$. Replacing $b$ by $t$ changes neither the linear coefficient in the first variable nor the coefficient of degree $p$ in the second, by Frobenius. Hence $\beta=-DG(0)$.

For the last calculation put $a_n=[b^n]A_b^{-1/2}$. By supersingularity $a_{p-1}=0$, since it is the Cartier coefficient of the invariant differential. The rational function
\[
 -y\sum_{j=0}^{(p-3)/2} a_{2j} x^{(p-3)/2-j}
   =-b^{-p}+a_{p+1}b+O(b^3)
\]
has exactly the required polar part and no other poles. Its difference from $G$ is constant. The coefficient of $b$ gives $DG(0)=a_{p+1}$. Finally $A_b^{p/2}=1+O(b^{4p})$ in characteristic $p$, proving the second equality.
\end{proof}

There is also a short expression directly in the level parameter. For either sheet put $t_\tau=1-2\tau$, to distinguish it from the local parameter. At any supersingular point with $t_\tau\ne0$ and the normalization of Lemma~\ref{signWeil}, one has
\begin{equation}\label{betaHasse11}
 \beta=-2t_\tau\,\theta H_0(\tau).
\end{equation}
To prove this, $a_{p-1}$ is the coefficient of $x^{p-1}$ in $L(x)^{(p-1)/2}$ by $x=b^{-2}$ and $L(x)=x^3A_b$. Translating $x$ by a constant cannot change this coefficient in characteristic $p$. Indeed $\binom{j}{p-1}$ vanishes for $p\le j\le3(p-1)/2$, and the lower degrees are immediate. Thus $a_{p-1}=H_0(\tau)$. Differentiate at fixed $b$, equivalently at fixed $x$, in the identity
\[
 \theta\eta=(u+vx)\eta+d(M/Y)
\]
of \S\ref{exact23}. Its denominators are invertible on the indicated smooth locus. In the Laurent expansion the coefficient of $b^{p-1}db$ in the exact differential vanishes since it is $p$ times the coefficient of $b^p$ in $M/Y$. Comparing the remaining coefficients in $\eta=-2A_b^{-1/2}\,db$ gives
\[
 \theta H_0=u H_0+v a_{p+1}.
\]
Now use $H_0=0$, $v=1/(2t_\tau)$ and Lemma~\ref{signWeil}. In particular the nonvanishing of $\beta$ follows also from simplicity of the zero of $H_0$.

This gives a second check on the relative sign of the two models. Since $H_0(1-\tau)^2=H_0(\tau)^2$, comparison of the leading coefficients gives
$H_0(1-\tau)=(-1)^{\lfloor p/4\rfloor} H_0(\tau)$.
The operator $\theta$ commutes with this involution, while $t_\tau$ changes sign. Thus $\beta_1/\beta_0=-(-1)^{\lfloor p/4\rfloor}=-\left(\frac{-2}p\right)$ by the four odd residues modulo eight. This recovers the sign from differential coefficients without applying an isogeny to the pairing.

\subsection{The torsion logarithm at height two}
All $p$-torsion now lies in the formal group. Indeed its special fibre is connected, hence the only geometric point of that fibre is zero. We continue to use the reduction map on integral elements of $\mathbb C_p$. Let $U,V$ be the points corresponding to $1/p,\rho_j/p$ in the complex uniformization, and write $t_*=t(U)$. Then $v_p(t_*)=1/N$ by the displayed multiplication series. Moreover the nonzero torsion coordinates are exactly $\gamma t_*$ for $\gamma\in\mu_N$. Indeed the action is free by linearity and gives the required number of points. Write $\rho_j^c$ for complex conjugation and use their reductions when working in $k$. The residue of $t(V)/t_*$ is $\rho_j\bmod p$ since $V=[\rho_j]U$ on $p$-torsion, with $2$ invertible here. The same argument gives
\[
 t(aU+bV)=\gamma t_*,
 \quad \gamma\bmod p=a+b\rho_j,\qquad
 \omega(Q_j(a,b))=\omega(2^j)\gamma^{p+1}
\]
for the nonzero points by inertness.

Evaluate \eqref{leadWeil} in mixed characteristic at $(U,V)$. We may use an integral polynomial representative in $x,y$ of bidegrees below $p^2$ since $[p]$ is distinguished of order $p^2$ by Weierstrass preparation. Lower coefficients absent in the reduction are divisible by $p$ on our unramified model. Since $(p+1)/N=1/(p-1)<1$ and $e_p(U,V)=\zeta_p$,
\[
 \overline{\pi/t_*^{p+1}}=\beta(\rho_j^c-\rho_j)=-2r\beta/2^j.
\]
The term $3\log_p(\gamma t_*)$ drops out of the weighted sum. In $\log L(\gamma t_*)$ summing against $\gamma^{p+1}$ selects indices $n\equiv m\bmod N$, with factor $N$. Only $n=m$ survives on division by $G$. Indeed at $n=m+lN$, $l\ge1$, the valuation after division is at least $l-v_p(n)$. This is positive, since $n\equiv-2-l\bmod p$ implies $v_p(n)=0$ for $1\le l<p-2$, and $p^l>(l+1)p^2>n$ thereafter. Using $\overline{G/\pi^s}=-1/s!=-1$, we obtain
\begin{equation}\label{logss}
 \overline{S_j^{\log}/G}
   =2^j(-2r\beta/2^j)^{-s}\overline{c_m}
   =2r\beta^{-s}\overline{c_m}.
\end{equation}
To spell out the last sign, write $a=-2r/2^j$. Since $a^p=-a$ and $s=p-2$, we get $2^j a^{-s}=2^j a^2/a^p=-2^j a=2r$. In the ordinary case the corresponding factor was $-2r$.

\subsection{Approach along the ordinary locus}
We now relate \eqref{logss} to the constant term in \eqref{finitepart}. Work over $k[[X]]$ in the deformation introduced above. Lift the special parameter $t$ to a formal parameter on this family on which the Teichm\"uller subgroup $\mu_{p-1}\subset\Zp^\times$ acts linearly.

For clarity, $t$ denotes the lifted parameter only within this calculation. Scalar multiplication by $\Zp$ exists coefficientwise in characteristic $p$ since the order of $[p^n]$ is at least $p^n$. Averaging a lift of $t$ as before preserves its reduction. Let $D_X$ be the invariant derivation with tangent $d/dt$. We have
\[
 [p](t)=h(X)t^p+d_0(X)t^{p^2}+\cdots,\quad
 D_X^p=h(X)D_X
\]
where $h$ has a simple zero and $d_0(0)=\overline{d_0}$. Indeed $[p]$ factors through relative Frobenius and commutes with $\mu_{p-1}$, so the exponents are $p$ times integers congruent to one modulo $p-1$. The first coefficient is the Hasse invariant in the chosen tangent trivialization, with a simple zero by the polynomial calculation and the double zero of $u_0$. For the normalizations, if the invariant differential dual to $D_X$ has expansion $(1+c t^{p-1}+\cdots)dt$, then $h=c$. To see this one may lift the curve and parameter to characteristic zero. The formal logarithm begins with $t+c t^p/p$ up to intermediate terms integral and zero modulo $p$. Comparing degree $p$ in $\ell([p](t))=p\ell(t)$ gives the assertion on reduction. The $p$th iterate of an invariant derivation is an invariant derivation in characteristic $p$, and $D_X^pt$ at zero is $-(p-1)!c=c$. This gives the stated second equality. The Hasse coefficient is also obtained by Cartier on the differential $dx_0/Y=Y^{-p}(X_0^3+X_0^2+\tau X_0/4)^{(p-1)/2}dx_0$ with $X_0=x_0$. The only contributing degree is $p-1$, recovering $H_0$ up to the change of trivialization.

Over an algebraic closure of $k((X))$ choose $P,B$ as in \S\ref{ordinary}. By properness $B$ specializes to zero, so we may use its formal coordinate. Put
\[
 v_*=t(B)^p,\qquad Y_*=v_*^{p-1},\qquad
 u_*=\left.\partial\, t(P(w'))\right|_{w'=1},
\]
where $w'$ here denotes the multiplicative coordinate on $\mu_p$, distinct from the projective coordinate $w$. By $\partial^p=\partial$ on $\mu_p$ we have $u_*^{p-1}=1/h$. In detail, $\partial$ transports to the restriction of $u_*D_X$ on the translated connected subgroup by invariance. Applying the $p$th iterate and comparing on the parameter gives the equality. Also
\[
 0=h(X)+d_0(X)Y_*+O(Y_*^2)
\]
by dividing $[p](t(B))=0$ by $t(B)^p$. The expansion is integral in $X,Y_*$ by the exponent restriction. Thus $Y_*\in k[[X]]$ is a uniformizer by the implicit function theorem. It is independent of the chosen generator since $t(bB)$ is $b\,t(B)$ for $b\in\Fp^\times$, using the Teichm\"uller lift for scalar multiplication on the group. More explicitly $Y_*=-h(X)/d_0(0)+O(X^2)$. Thus $(u_*v_*)^{p-1}=Y_*/h$ is a unit power series, so $u_*v_*$ is also a unit power series since $k$ is algebraically closed and $p-1$ invertible.

The constant coefficient of $u_*v_*$ is $\beta^{-1}$. Indeed differentiate $e_p(P(w'),B)=w'$ at one using an integral representative of the pairing in the family. Such a representative exists in the completed ring since the special pairing is supported on the formal neighbourhood and $[p]$ is distinguished over $k[[X]]$. The derivative in the first coordinate at zero has expansion
\[
 \beta\,t(B)^p+O(t(B)^{p+1})+O(X)
\]
by \eqref{leadWeil}.

Since $\operatorname{ord}_X t(B)=1/(p(p-1))$, multiplying by $u_*$ gives $1=\beta u_*v_*+o(1)$.

We next identify the necessary jet of the uniformizer. Under the deformation of $\alpha$ used in \eqref{CMsub}, take the image of $B$ as generator. On the central fibre the map on formal parameters is $t\mapsto at+O(t^{p^2})$ by the choice of the special coordinate. In the family it is $at+O(t^{p^2})+O(Xt)$. Consequently
\[
 \frac{v_*(X')}{v_*(X)}
   =a^p+O(v_*^{p^2-1})+O(X^p),\qquad
 Y_*(X')=\lambda_*Y_*(X)+O(X^4).
\]
Here $a^{p(p-1)}=a/\bar a$ and $v_*^{p^2-1}=Y_*^{p+1}$. Since $\lambda_*^2\ne1$, comparison of the quadratic and cubic coefficients in \eqref{CMsub} gives
\begin{equation}\label{jetscale}
 Y_*=\kappa_* w+O(w^4),\qquad \kappa_*\ne0 .
\end{equation}
Indeed write $Y_*=\kappa_*w+c_2w^2+c_3w^3+O(w^4)$. Substitution on the left gives coefficients $c_j\lambda_*^j$ for $j=2,3$, while on the right the coefficients are $c_j\lambda_*$. Since $\lambda_*\ne0$ and $\lambda_*^2\ne1$, both $c_j$ vanish. The construction works for each of the two curves in the same variable $w$.

\subsection{The surviving coefficient}
Choose $f$ on the deformation lifting its special divisor with unit leading coefficient. Write the Laurent expansion
\[
 D_X^s\log f=\sum_{j\ge-s}d_j(X)t^j,\qquad d_j(X)\in k[[X]].
\]
Then $d_{ps}(0)=\overline{c_m}$ by \eqref{topjet}. Substituting $bB$ in this series is legitimate since its parameter has positive valuation. In the definition of $W$ the multiplicative derivative corresponds to $u_*D_X$. Raising to the $p$th power and using the linear action of $b$ gives

\[
 W(A_j(X))^p=
 -(u_*v_*)^{ps}
   \sum_{\substack{l\ge-s\\ l\equiv-1\bmod p-1}}
      d_l(X)^p\,Y_*^{(l-ps)/(p-1)} .
\]
Here $j$ labels the chosen curve. The sum over $b$ is $-1$ for the displayed exponent condition and zero otherwise. Indeed the scalar multiplying $d_l(X)^p$ before summing is $u_*^{ps}b^{1+pl}v_*^l$. The sum over $b\ne0$ is zero unless $p-1\mid 1+l$, in which case it gives the sign $-1$. Also $ps\equiv-1\bmod p-1$, so the remaining power $v_*^{l-ps}$ is $Y_*^{(l-ps)/(p-1)}$. The smallest possible $l$ is $-1$, so the lowest exponent of $Y_*$ is $-(p-1)$. Thus replacing the coefficient power series $(u_*v_*)^{ps},d_l(X)^p$ by their constants changes the expression by $O(Y_*)$ since each error starts in degree at least $p$. In particular
\[
 [Y_*^0] W(A_j(X))^p= -\beta^{-ps}(\overline{c_m})^p .
\]

To transfer this constant term via \eqref{jetscale} we need a sharper bound on the remaining poles. At the special fibre $D^p=0$ on rational functions, so $D^3(D^s\log f)=D^p(Df/f)=0$. Through degree $ps$ in the input series this implies
\[
 d_l(0)=0\quad\text{if}\quad l\not\equiv0,1,2\pmod p .
\]
Indeed replacing $D$ by $d/dt$ in the three derivatives costs terms starting at $N-s-3>ps-3$, and the coefficient is multiplied by $l(l-1)(l-2)$. For a negative power $-b$ of $Y_*$ one has $l=ps-b(p-1)\equiv b\bmod p$, $1\le b\le p-1$. Only $b=1,2$ survive. For either exponent, \eqref{jetscale} yields
\[
 Y_*^{-b}=\kappa_*^{-b}w^{-b}(1+O(w^3))
         =\kappa_*^{-b}w^{-b}+O(w^{3-b}).
\]
The exponent $3-b$ is positive. Thus neither negative power changes the constant on passing to $w$. Therefore
\begin{equation}\label{ssW}
 [w^0]W(A_j(X))^p=-\beta^{-ps}(\overline{c_m})^p.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{I}]
Here the ordinary identity \eqref{ordinaryR} is used on the generic fibre of the deformation. Although the special fibre is supersingular, $h(X)$ has simple zero and hence is invertible in $k((X))$. We take the constant coefficient only after evaluating both sides as Laurent series in $w$ and after the $p$th power on the left. Compare \eqref{ssW} with \eqref{logss}. As $r^p=-r$, on each sheet separately
\[
 (\overline{S_j^{\log}/G})^p=2r[w^0]W(A_j(X))^p .
\]
Subtract the formula for $j=1$ from that for $j=0$. By \eqref{logvalue}, \eqref{ordinaryR} on the generic fibre, and \eqref{finitepart}, we get
\[
 4\overline{d_2}\epsilon\,i^p E_{p-3}
   =-\frac{2r\overline{d_2}}{40}
           \frac{\mathcal J_p(-1/324,23/260)}{T_0^p}.
\]
The element $\overline{d_2}=15/4$ is nonzero at the primes in question. Dividing by it and multiplying by $-20T_0^p/r$ produces the factor $-80i^pT_0^p/r$. As $-1/r=1/r^p$, this gives
\[
 \mathcal J_p(-1/324,23/260)
       =80\epsilon (iT_0/r)^p E_{p-3}
       =\frac{200}{9}\epsilon E_{p-3}.
\]
Combining this calculation with Theorem~\ref{H} gives the evaluation for every prime $p\ge17$. By Theorems~\ref{B} and~\ref{E} this proves (2.26) for all such primes and all positive multipliers. The four smaller primes $5,7,11,13$ are covered in \S\ref{exact23}. Together with \cite[Theorem G]{facpub} and \cite[Corollary C]{multipub} for the two companion bases, this proves the three formulas in Sun's Conjecture 23.
\end{proof}

\section{The two companion formulas by the same argument}\label{companion23}

\begin{proof}[Proof of Theorem~\ref{all23}]
We now derive the two earlier formulas independently of their use in \S\ref{mod23}. We include the third normalization in the tables. Write $m$ for the norm of $\xi$, replacing the logarithmic coefficient index called $m$ in \S\ref{inert} by $m_*=(p+1)(p-2)$.

\subsection{The three differential lines and their transfers}
Let $\xi=i\sqrt m$, $z_0=256/b=1-T_0^2$, $t=\pm T_0$ and $d=C'/A'$. In each row take $f(X)=A'X+C'$ and $S_b(n)=\sum_{0\le k<n}f(k)g_k$ with the corresponding base. The certificate of Lemma~\ref{eigen23} gives
\[
\begin{array}{c|r|rr|c|c|c}
 m&b&A'&C'&T_0&\rho&u+v\rho/(2m)\\\hline
 4&648&7&1&7/9&2/3+6t/7&-1/14\\
 5&-1024&20&3&\sqrt5/2&5/6+t&-3/40\\
 13&-82944&260&23&5\sqrt{13}/18&(13+126t/5)/6&-23/520
\end{array}
\]
For the two additional rows take $P_0,Z$ from $\tau=(1-t)/2$ as in \S\ref{exact23}. In the coefficient recursion for $h$ take degrees $2,\ldots,7$ for $m=4$ and $2,\ldots,9$ for $m=5$. Solving the $m-1$ equations of degrees $m+1,\ldots,2m-1$ and reversing gives coprime $U,B_0$ with leading coefficients one satisfying \eqref{isogeny23}. These finite rational identities, including $-[q]B^*=\rho$, are checked on both sheets by \texttt{companions.py} and \texttt{cm.py}. In the even-degree case a nonzero kernel point of order two contributes one simple root of $B_0$, since its abscissa is ramified of degree two. Opposite pairs contribute double roots as before. Thus the sum with multiplicities is still $\rho$. The eigenline calculation gives
\[
 \nu=\nabla_\theta\eta+(d/2)\eta,\qquad
 f(\nabla_\theta)\eta^2=2A'\eta\nu
\]
in all three cases.

At a regular prime $p\ge5$ we have $p\nmid mA'$ and $t$ a unit. Apply Lemma~\ref{quartcompare} and close the map on the conjugate sheet. The determinant calculation is unchanged, with signs
\[
 \left(\frac{-m}p\right)\left(\frac{1-z_0}p\right)=\epsilon ,
 \qquad
 m(1-z_0)\in\{(14/9)^2,(5/2)^2,(65/18)^2\},
\]
respectively. This proves that the residual polynomial vanishes. The first reduction is constant also at $p=5$ when $m=4$. Indeed the power-sum argument of \S\ref{digit} through precision four applies. At $s=4$ the only potentially offending denominator is five and $X^{\underline5}\equiv X^5-X$ cancels it in the mixed difference. At $s=5$ the extra factor $5\mid H_5^*$ compensates for the denominator $s$. All $s\ge6$ have $b_s\ge4$ by the estimates of \S\ref{exact23}. Thus the block has degree at most three modulo $5^4$, giving constant reduction after division.

At the additional branch pairs $(m,p)=(4,7),(5,5)$ the even solutions, remainder bounds and scaled Frobenius of \S\ref{exact23} apply to the same curve family, now at the corresponding $t$. In both cases $C'$ is a unit. The guarded divisions at $0,\ldots,64$ give
\[
\begin{array}{cc|cccc}
 m&p&\operatorname{rem}_*G_{\epsilon p}\bmod p^6&
 J_e(0)/p^3\bmod p& c_e\bmod p &[X^j]J_e\bmod p^5\ (j\ge2)\\\hline
 4&7&0&6&4&0\\
 5&5&0&3&0&0
\end{array}
\]
Here $[X]J_e$ is divisible by $p^4$ as well, by the definition of $c_e$. As in \S\ref{exact23}, the unit constant remainder and the twelfth-root constraint fix the sign and the scalar exactly. This proves \eqref{hyp} and constant first reduction at every prime in all three rows. For $p=5,7,11,13$ it remains to test $n=1$. Direct summation modulo $p^4$, division of the difference by $p^3$ and multiplication by $b/24$ give
\[
\begin{array}{c|rrrr}
 &5&7&11&13\\\hline
 648&0&6&1&5\\
 -1024&3&4&7&7\\
 -82944&0&5&7&3
\end{array}
\]
These are precisely the required digits $bc'E_{p-3}$. The file \texttt{companions.py} checks them with the integer recurrence
$E_0=1$, $E_{2j}=-\sum_{i<j}\binom{2j}{2i}E_{2i}$.

For $p\ge17$, taking coefficients as in \S\ref{digit} gives
\[
 r_0=0,\qquad r_1=\epsilon,\qquad r_2/r_1=q_p(b),\qquad
 (z_0-1)W(1)=A'\epsilon\,\mathcal J_p(z_0,d)\pmod p .
\]
Indeed degree three gives $A'(r_3-Qr_2+Q^2r_1/2)$ and the two-shift calculation converts this to the stated right side. The identity \eqref{reg23}, including its local proof at a pole, uses precisely these first three coefficients. This argument has not used either earlier evaluation.

\subsection{The marked lattices}
For $m=5,13$ take the lattices of \S\ref{ordinary} with $\rho_0=\xi$, $\rho_1=(1+\xi)/2$. For $m=4$ take $\rho_0=2i$, $\rho_1=i$. Write $A_j=\mathbb C/(\mathbb Z+\rho_j\mathbb Z)$. In every case
\[
 Q_j(a,b)=2^j |a+b\rho_j|^2=\det((a,b)^t,\xi(a,b)^t)
\]
where the second column uses the multiplication matrix in the lattice basis. The map from $A_1$ to $A_0$ given by multiplication by two is the marked quotient at $T_0$.

For $m=5$, the Minkowski bound $2\sqrt{20}/\pi<3$ leaves the nonprincipal ideal $(2,1+\xi)$ of norm two, whose square is $(2)$. Thus the same two lattice classes occur as for $m=13$. The principal invariant is positive. At $T_0=\sqrt5/2$, $v=(1-T_0)/(1+T_0)$ lies between $-1/4$ and zero. The invariant $64(1+4v)^3/v$ is negative, the other positive. The degree-five certificate gives the full maximal order in characteristic zero. The degree-two kernel is unique up to automorphisms by the unique ideal above two, as in \S\ref{ordinary}.

For $m=4$ one has $v=1/8$. The source invariant is $1728$, and its target has invariant $66^3$. On the square lattice the unique order-two subgroup fixed by multiplication by $i$ gives another square lattice by quotienting by the kernel of $1+i$. The other two subgroups are exchanged by $i$ and give isomorphic marked curves. Take the generator $1/2$ of one of them. The quotient lattice, rescaled by two, is $\mathbb Z+2i\mathbb Z$. This proves the assertion, including the choice of sheet. On both curves the endomorphism of differential $2i$ is unique in characteristic zero. The order $\mathbb Z[2i]$ becomes the full local order at every odd prime, even on the conductor-two curve.

\subsection{The two logarithmic constants}
Keep $G,\psi,d_2,C_\psi$ as in \S\ref{ordinary}. For each $m$ write
\[
 D_m(s)=\frac12 \sum_{j=0}^1(-1)^j
       \sum_{(a,b)\in\mathbb Z^2\setminus\{(0,0)\}}
        \omega(Q_j(a,b))Q_j(a,b)^{-s}.
\]
As in \eqref{genus}, the translated Epstein calculation gives the difference of the two complex weighted logarithms as $-d_2D_m'(0)$. For $m=5,13$ we get
\[
 D_m(s)=L(\chi_{-4}\omega,s)L(\chi_m\omega,s).
\]
Indeed $Q_1=2a^2+2ab+(m+1)b^2/2$ represents an odd prime only in the class $3\bmod4$ since $b$ is then odd and $(m+1)/2\equiv3\bmod4$. The odd primes represented by $Q_0$ are $1\bmod4$. The two ramified signs at $2,m$ are respectively negative and positive. The inert factors follow by opposite signs, and the factors above $p$ are omitted. The same residue calculation as for $13$ gives
\[
 B_{1,\chi_m\omega}\equiv
 \frac1{2m}\sum_{b=1}^{m}\chi_m(b)b^2
 =\begin{cases}2/5&m=5,\\2&m=13\end{cases}\pmod p .
\]
For $m=5$ the numerator is $1-4-9+16=4$.

For $m=4$ use the Gaussian lattice and put $q_*=\omega(2)2^{-s}$. Let $Z_*(s)$ be the sum of $\omega(\mathrm N x)(\mathrm N x)^{-s}$ over all nonzero Gaussian integers. The Euclidean algorithm and four units give
$Z_*(s)=4L(\omega,s)L(\chi_{-4}\omega,s)$.
The subseries with odd norm is $(1-q_*)Z_*$, by removing the multiples of $1+i$. Of these exactly half the sum has even imaginary coordinate, by multiplication by $i$. Among the remaining Gaussian integers those with even imaginary coordinate also have even real coordinate and contribute $q_*^2 Z_*$. Thus the first lattice sum in $2D_4$ is $((1-q_*)/2+q_*^2)Z_*$. The second is $q_* Z_*$. Subtracting yields
\[
 D_4(s)=(1-q_*)(1-2q_*)L(\omega,s)L(\chi_{-4}\omega,s).
\]
The even factor $L(\chi_{-4}\omega,s)$ vanishes at zero. Thus no derivative of the prefactor is needed. Also
\[
 B_{1,\omega}=\frac1p\sum_{a=1}^{p-1}a\omega(a)
 \equiv \frac1{2p}\sum_{a=1}^{p-1}a^2\equiv\frac1{12}\pmod p.
\]
Indeed $\sum_a\omega(a)^2=0$ and $(a-\omega(a))^2\equiv0\bmod p^2$. Multiplying by $(1-2)(1-4)$ gives the effective Bernoulli factor $1/4$.

In all three rows the trace argument transfers the logarithm identity to the $p$-adic embedding. In the Gaussian case complex conjugation preserves the new lattices, and the prefactor at zero transforms with $\omega$ under each embedding. Thus exactly the same proof applies, with the $p$-integral factor in place of $B_{1,\lambda}$. Denote its reduction by $b_m^*$, so that
\[
 (b_4^*,b_5^*,b_{13}^*)=(1/4,2/5,2),\qquad
 \overline{(S_0^{\log}-S_1^{\log})/G}
   =2b_m^*\overline{d_2}\epsilon\,i E_{p-3}.
\]

\subsection{Passage to ordinary and supersingular values}
For split primes $\xi$ has two distinct $p$-adic eigenvalues, and the determinant identity for $Q_j$ gives $-2rab$ in the oriented basis, with $r=\overline\xi$. Thus \eqref{ordinaryR} and the ordinary calculation give
\[
 \frac{r\overline{d_2}}{20}\frac{\mathcal J_p(z_0,d)}{T_0}
    =2b_m^*\overline{d_2}\epsilon i E_{p-3}.
\]
At inert primes $\mathbb Z_p[\xi]$ is the unramified quadratic order in every row. Its Teichm\"uller group linearizes the formal parameter, and $\rho_j^c-\rho_j=-2r/2^j$ on reduction. Thus \eqref{logss} holds unchanged with the logarithm index $m_*$. For the deformation in \eqref{CMsub} take
\[
 \begin{array}{c|ccc}
 m&4&5&13\\\hline
 \alpha&1+\xi&2+\xi&2+\xi\\
 \deg\alpha&5&9&17
 \end{array}
\]
In this table $m=4,5,13$ labels the three families. The choice for $m=4$ has norm $1+4=5$, and in the other rows the norm is $4+m$. Each degree is prime to the inert prime under consideration, since $17$ is split for $m=13$. At $m=4$ the generator $1/2$ maps to $1/2+i$ modulo the square lattice, and the dual marking on the target is also preserved since $\xi=2i$ kills the generator $i$ of that marking modulo $\mathbb Z+2i\mathbb Z$. In the other two cases the endomorphism is a unit at the ramified ideal above two. In each row the tangent eigenvalue $a$ satisfies $a\ne\bar a$ and $a+\bar a\ne0$, so $(a/\bar a)^2\ne1$. Consequently the cubic-jet argument applies without a change of order, including at the square lattice with its extra unmarked automorphisms. The initial logarithmic derivative $-d/2$ comes from the differential-line table. Hence \eqref{ssW} and $r^p=-r$ give
\[
 -\frac{r\overline{d_2}}{20}\frac{\mathcal J_p(z_0,d)}{T_0^p}
    =2b_m^*\overline{d_2}\epsilon i^p E_{p-3}.
\]
The factor $iT_0/r=T_0/\sqrt m$ is rational in all three rows. The two cases therefore agree and give
\[
 \mathcal J_p(z_0,d)=40 b_m^*\frac{T_0}{\sqrt m}\epsilon E_{p-3}
   =\frac{(256-b)c'}{A'}\epsilon E_{p-3}.
\]
 The three rational coefficients are
\[
 40\cdot\frac14\cdot\frac7{18}=\frac{35}9,\qquad
 40\cdot\frac25\cdot\frac12=8,\qquad
 40\cdot2\cdot\frac5{18}=\frac{200}9 .
\]
Since $z_0-1=(256-b)/b$, the formula $(z_0-1)W(1)=A'\epsilon\,\mathcal J_p(z_0,d)$ gives
\[
 W(1)\equiv\frac{b A'\epsilon}{256-b}
             \cdot\frac{(256-b)c'}{A'}\epsilon E_{p-3}
       =bc'E_{p-3}\pmod p .
\]
Finally $b^{n-1}/\binom{4n}{n,n,n,n}=1/(b g_n)$, so Sun's original quotient is $W(n)/b$. Constant first reduction gives $W(n)\equiv bc'E_{p-3}\bmod p$ for every $n$. This proves the three claims without invoking the previous companion evaluations.
\end{proof}

\section{Code and reproducibility}\label{code23}
The computational supplement \cite{softwareSeries} contains the code and reference outputs for this paper in directory \texttt{C23}. From the archive root run \texttt{python3 replay.py --paper 23} with assertions enabled. The full archive, including the instructions for independent checks, is available at \href{https://doi.org/10.5281/zenodo.25704917}{doi:10.5281/zenodo.25704917}.
The five-digit and two-period computations were repeated on an NVIDIA GeForce RTX 3050 with CUDA. The ordered outputs matched the independent CPU records by SHA-256. The program \texttt{records.py} compares the stored streams and verifies both period congruences for $96{,}463$ primes starting at $17$. These bounded comparisons check the formulas independently of the general argument.

Run \texttt{python3 cm.py} with SymPy to check the rational maps and guarded branch divisions of \S\ref{exact23}. Run \texttt{python3 companions.py} for the four additional rational maps, the two additional branch divisions and the twelve small-prime values of \S\ref{companion23}. Run \texttt{python3 eisenstein.py} with python-flint for independent polynomial and Fourier checks of \S\ref{mod23}. To repeat the five- and twelve-digit tests of \S\ref{five23} in a fresh copy of \texttt{Lifts}, use
\begin{verbatim}
g++ -std=c++17 -O3 -fopenmp host.cpp -o host
python3 lift.py ./host 100000
python3 deep.py
\end{verbatim}
For the independent CUDA products compile \texttt{quartic.cu} with \texttt{nvcc} and give the resulting executable to \texttt{lift.py} in place of \texttt{./host}. The optional last argument \texttt{sieve} selects the supplementary CUDA prime enumeration on the original installation. The CPU enumeration alone suffices to replay the identity checks.

To reproduce Theorem~\ref{C} from integer arithmetic, run
\begin{verbatim}
python3 three.py 7 3000 > run.txt
cmp run.txt three.txt
python3 twist.py > small.txt
cmp small.txt twist.txt
python3 compare.py
\end{verbatim}
The first file gives the prime, working precision $\min(p-1,32)$, $J(1)/p^3$, slope, and the digest of the samples and quotient. The second supersedes all rows below $37$ and covers $5,13$ as well. It lists the coefficients of $J_e$ in ascending order up to the last nonzero coefficient at precision $32$. The third script makes 115 direct comparisons using products of ordinary binomials. Keep assertions enabled.

The script \texttt{jets.py} expands the defining rational functions by truncated products. It tests the all-order identity, including repeated parameters, and compares the predicted slope with the original sum at two lengths. The shared computational supplement contains \texttt{layer.cu}, \texttt{layer.py} and \texttt{run\_layer.py}. Starting with $A=1,C=0$, take the coefficient and derivative of the $k$th summand in $U$ by multiplying $A+YC$ at each step by the first two Taylor terms of
\[
 \frac{4w(w^2-1)}{b(k+Y)^3},\qquad w=4(k+Y)-2 .
\]
The numerator derivative is $16(3w^2-1)$. Carry a common denominator multiplied by $bk^5$ per step to include division by $k^2$. An independent fraction accumulates the alternating sum. The kernel checks \eqref{test} with host-side comparison for all $78496$ primes $5\le p\le10^6$. This count includes four arithmetic checks outside Theorem~\ref{B}. The program \texttt{direct.cpp} also tested the original length-$p$ sum modulo $p^4$ on the $24$ archived rows, including $5$ and the final four primes. The full GPU list was checked against a CPU sieve. 

The full table is in \texttt{half\_length.txt}. For a separate computation in the prime field we use \texttt{independent.cpp}. The inverse table is initialized by $x_1=1$ and
\[
 x_i=-\lfloor p/i\rfloor x_{p\bmod i}\pmod p
\]
since $p\bmod i\equiv-\lfloor p/i\rfloor i$. At step $k$ put $x=x_k$, $P=4(4k-2)((4k-2)^2-1)$, $Q'=16(3(4k-2)^2-1)$ and $h=P x^3/b$. Differentiating the ratio, update simultaneously
\[
 A'=h A,\qquad C'=h C+Q'x^3A/b-3x A' .
\]
Add $x((x+Q)A'-C')$ to a sum initialized at zero. Twice the result minus $Q^2$ gives the parenthesis in \eqref{test}. After $k=(p-1)/2$, $A'$ and $C'$ both vanish until the end of the polynomial, since at least two of the factors $4i-3,4i-2,4i-1$ accumulated in the numerator have become zero modulo $p$. The cubic $P$ and its derivative are generated by differences. For $P$ the initial value and three forward differences are $24,816,2304,1536$. For $Q'$ they are $176,1536,1536$.

For implementation put $R=2^{32}$, represent $u$ by $Ru\bmod p$, and multiply two representatives to obtain $a$. With $v=-ap^{-1}\bmod R$, reduce $(a+vp)/R$ by at most one subtraction of $p$. Indeed $a<p^2$, $0\le v<R$ and $p<10^6$, so the numerator fits into 64 bits. The separate computation of $Q$ works modulo $p^2$ with products below $10^{24}$ in unsigned 128-bit arithmetic. The two computations agree in both output columns over the complete interval.

For a direct control of Theorem~\ref{all23} run \texttt{python3 lengths.py}. For each of the twelve primes from $5$ through $43$ take the distinct positive multipliers
\[
 \{1,\ldots,5\}\ \cup\
 \{p^a+i: a=1,2,\ -1\le i\le1\}\ \cup\
 \{\lfloor jp/4\rfloor+i:1\le j\le3,\ 0\le i\le1\}.
\]
For $p\le13$ add $p^3-1,p^3,p^3+1$. To avoid dividing by nonunits in a residue ring write $g_j=p^{v_j}u_j$ with $u_j$ a unit. At step $j$ remove the $p$-parts separately from $4(4j-3)(4j-2)(4j-1)$ and $bj^3$, add the valuation difference to $v_{j-1}$ and multiply $u_{j-1}$ by the ratio of the unit parts. Accumulate the original weighted sum, recording its values at $n,pn$. Work modulo $p^{4+\max C_p(n)}$ for that list. Legendre's formula checks $v_n$ independently, and ordinary binomial coefficients check the units at $n\le100$. Each difference must be divisible by $p^{3+C_p(n)}$. Dividing by that power leaves a first digit which must equal $bc'E_{p-3}u_n(n/p^{v_p(n)})^3$. The $192$ pairs $(p,n)$ gave $576$ successful tests over the three bases, including $C_p(n)=9$ and sums of length $79550$. This calculation does not use the comparison or a period evaluation.

The directory \texttt{Orbit} contains a separate check of \eqref{newidentity} at both bases for all $96{,}463$ primes from $17$ through $1{,}250{,}000$, of which $48{,}223$ are split and $48{,}240$ inert. The script \texttt{joint.py} checks $9u=25v=200c$, where $u,v$ denote twice the two period values computed by the coefficient and derivative recurrence above, and $c$ is the alternating half sum. The CUDA recurrence in \texttt{joint.cu} clears denominators and the independent CPU version in \texttt{plain.cpp} uses the inverse table above. The SHA-256 digests agreed for the full six-column data stream, including two unrelated minors and three smaller control primes.

\subsection{An independent test of the height-two calculation}
The file \texttt{supersingular.py} checks the constant-term calculation at the eight inert primes from $17$ through $101$. The following details specify exactly what is tested. In a short Weierstrass model put $x=b^{-2}$, $y=b^{-3}\sqrt{A_b}$, where $A_b=1+P_0 b^4+Z b^6$. Here $b$ is a local variable. Normalize $t=b+O(b^2)$, so its invariant differential is $db/\sqrt{A_b}$. Let $H(b)=b^{-1}\int_0^b A_x^{-1/2}dx$. Linearity under $\mu_N$ shows that the formal logarithm in $t$ is $t+O(t^{p^2})$, hence $t=bH(b)+O(b^{p^2})$. The coefficients needed in $H$ are integral since $t$ is integral. The script expands $A_b^{-1/2}$ modulo $p^2$, checking by squaring. At indices below $p^2-1$ integrating loses at most one digit. Moreover
\[
 \overline{d_0}=\overline{\frac{[b^{p^2-1}]A_b^{-1/2}}{p}}.
\]
Indeed in degree $p^2$ of the formal logarithm identity for $[p]$, all coefficients of $[p]$ below this degree are multiples of $p$, and the logarithm through degree $p^2-1$ is integral. Its term of degree $p^2$ on the left is multiplied by $p^{p^2}$, and the same term on the right by $p$.

For $l=ps,ps-2(p-1)$ and $n=l+s$, inversion of the logarithm by residues gives
\[
 d_l(0)=
 \left(\prod_{j=1}^{s-1}(n-j)\right)
 [b^n]\,\frac{3+P_0 b^4}{A_b}\,H(b)^{-n}\pmod p.
\]
To see this, take the residue of $t^{-n}df/f$ with $f=b^3/\sqrt{A_b}$ and substitute $b$. Since $n>0$, the residue computes $n[t^n]\log L(t)$, even if $p\mid n$, by working first over the fraction field. Subsequent differentiation gives the displayed product. The same bound as in \eqref{topjet} removes the corrections to $D$. Modulo $p$, $H(b)^{p^2}\equiv1\bmod b^{p^2}$, allowing ordinary positive powers.

Write $k_j=-h_j'(0)/\overline{d_{0,j}}$ with the derivative in $X$ and indices for the two sheets. This gives $Y_{*,j}=k_j X+O(X^2)$. In the trivialization just used, $h_j=H_0(\tau)$ because $dx/Y=-2db/\sqrt{A_b}$ and $(-2)^{p-1}=1$ in $k$. The quotient from sheet one to sheet zero has linear coefficient $\delta_2$ with $\delta_2^2=-2$ by the rescaling above. The degree-two compatibility of the Weil pairing with isogenies gives
\[
 \frac{\beta_1}{\beta_0}=\frac{\delta_2^{p+1}}2
      =-(-2)^{(p-1)/2}=:\chi_2.
\]
This follows also by comparing the leading terms of $e_p(\phi U,\phi V)=e_p(U,V)^2$. Put
\[
 L_b=d_{ps-b(p-1),0}(0)^p k_0^{-b}
      -\chi_2 d_{ps-b(p-1),1}(0)^p k_1^{-b},\qquad b=0,2.
\]

The notation $d_{l,j}$ distinguishes the sheets in the preceding coefficient formula. The predicted leading coefficient in $X$ of $T^p\mathcal R_p$ is $J_{-2}=-c^2/2$ by \S\ref{mod23}. Its constant term in $w$ is $J=\mathcal J_p$. Thus \eqref{ordinaryR} and the two surviving orders in \eqref{ssW} predict
\[
 L_0 J_{-2}=L_2 J,\qquad
 \left(\frac{40 T_0^p L_2}{\overline{d_2} J_{-2}}\right)^{p-1}
       =(-\overline{d_{0,0}})^{ps}.
\]
Indeed $\beta_0^{p-1}=-\overline{d_{0,0}}$ from the constant coefficient of $(u_*v_*)^{p-1}$. These are the two tests performed, using $J=200\epsilon E_{p-3}/9$ from the alternating sum. This checks the scale up to a $(p-1)$st root of unity. The script also verifies that all required divisions by $p$ are exact.

\subsection{A signed check on all three families}
The command \texttt{python3 orientation.py} additionally computes $\beta$ in each sheet of each family directly from Lemma~\ref{signWeil}. In the notation of \S\ref{companion23}, work in $\Fp[\sqrt m]$, interpreted for this calculation as the algebra $\Fp[R]/(R^2-m)$, and put $h=(p-1)/2$. Expand
\[
 \beta=-\sum_{4i+6j=p+1}\binom hj\binom{h-j}i P_0^i Z^j .
\]
An independent extraction from the integrated series is $-2[b^{p+1}]H(b)$ since $p+2\equiv2\bmod p$. For a third extraction the code differentiates the Hasse polynomial and tests \eqref{betaHasse11} on both sheets. In addition to the two identities just discussed the program tests
\[
 \beta_1=\chi_2\beta_0,\qquad
 \beta_0^{p-1}=-\overline{d_{0,0}},\qquad
 \beta_0^{ps}=\frac{40T_0^p L_2}{\overline{d_2}J_{-2}}.
\]
The last equality uses the leading term itself before raising to the power $p-1$. It follows by taking the $X^{-2}$ coefficient of \eqref{ordinaryR}, using $Y_{*,j}=k_jX+O(X^2)$ and the two allowed pole orders. Since $ps$ is odd the test fails if both $\beta$ signs are reversed, an explicit negative control. For $J$ in the relative constant-term test the program uses the three predicted coefficients of $\epsilon E_{p-3}$ in \S\ref{companion23}, evaluated using the alternating half sum. For the $m=4$ row $T_0=7/9$ is entered as a rational number, without choosing an element squaring to four in the coefficient algebra.
\[
 \begin{array}{c|c|r|r}
 m&\text{prime interval}&\text{inert primes}&\text{reversed signs rejected}\\\hline
 13&17\text{--}251&25&25\\
 5&17\text{--}101&10&10\\
 4&17\text{--}101&10&10
 \end{array}
\]
The output records $m,p,J_{-2},J$ and the pairs of coordinates for $\beta_0$ and the last right side. For $m=13$ the two zeros of $J$ at $149$ and $241$ do not remove the sign check, since it uses the nonzero principal part. These finite tests are supplementary to the proofs.

\section{Provenance}
ChatGPT and OpenAI Codex assisted with the mathematical arguments, numerical tests, adversarial review and writing. The three HexagonMath references are public preprints. The differential form in \cite[(F5)]{pm} motivates the two-shift pairing. The transfer and the comparison are adapted from \cite{multipub}. The quartic argument is given here from direct image and intertwiner uniqueness. The independent derivation in \S\ref{companion23} preserves the credit for the two earlier formulas. The text combines human writing and AI-generated material. Some parts of this contribution have been checked and understood by a human. No formal verification of the general arguments or independent peer review is claimed.


\begin{thebibliography}{99}
\bibitem{sun} Z.-W. Sun, \emph{Open conjectures on congruences}, Nanjing Univ. J. Math. Biquarterly \textbf{36} (2019), 1--99. \href{https://doi.org/10.3969/j.issn.0469-5097.2019.01.01}{doi:10.3969/j.issn.0469-5097.2019.01.01}.
\bibitem{facpub} S. Pineda Montoya, \emph{Supercongruences for factorial blocks at complex multiplication parameters}, \href{https://hexagonmath.org/2612.00907v1}{HexagonMath 2612.00907v1} (2026).
\bibitem{multipub} S. Pineda Montoya and V. Men{\dj}u\v{s}i\'c, \emph{Multiplier transfer and exact denominators for cubic and quartic factorial sums}, \href{https://hexagonmath.org/2612.09021v1}{HexagonMath 2612.09021v1} (2026).
\bibitem{pm} S. Pineda Montoya and V. Men{\dj}u\v{s}i\'c, \emph{Supercongruences for Ap\'ery-like sequences and truncated periods}, \href{https://hexagonmath.org/pdf/2612.08173v1}{HexagonMath 2612.08173v1} (2026).
\bibitem{katzoda} N. M. Katz and T. Oda, \emph{On the differentiation of de Rham cohomology classes with respect to parameters}, J. Math. Kyoto Univ. \textbf{8} (1968), 199--213.
\bibitem{etesseone} J.-Y. \'Etesse, \emph{Images directes I. Espaces rigides analytiques et images directes}, J. Th\'eor. Nombres Bordeaux \textbf{24} (2012), 101--151. \href{https://doi.org/10.5802/jtnb.790}{doi:10.5802/jtnb.790}.
\bibitem{etesse} J.-Y. \'Etesse, \emph{Images directes III. $F$-isocristaux surconvergents}, \href{https://arxiv.org/abs/0910.4435}{arXiv:0910.4435}, Theorem 3.1.
\bibitem{bo} P. Berthelot and A. Ogus, \emph{Notes on Crystalline Cohomology}, Princeton University Press, 1978. \href{https://doi.org/10.1515/9781400867318}{doi:10.1515/9781400867318}.
\bibitem{ked} K. S. Kedlaya, \emph{Frobenius structures on hypergeometric equations}, Contemp. Math. \textbf{779} (2022), 133--158. \href{https://arxiv.org/abs/1912.13073}{arXiv:1912.13073}.
\bibitem{advanced} J. H. Silverman, \emph{Advanced Topics in the Arithmetic of Elliptic Curves}, Graduate Texts in Mathematics 151, Springer, 1994, Chapters II, IV and V.
\bibitem{zagier} D. Zagier, \emph{Elliptic modular forms and their applications}, in \emph{The 1-2-3 of Modular Forms}, Springer, 2008, 1--103. \href{https://doi.org/10.1007/978-3-540-74119-0_1}{doi:10.1007/978-3-540-74119-0\_1}.
\bibitem{dlmf} NIST Digital Library of Mathematical Functions, \href{https://dlmf.nist.gov/25.11}{\S25.11, Hurwitz zeta function}, equations (25.11.13) and (25.11.18).
\bibitem{katzmazur} N. M. Katz and B. Mazur, \emph{Arithmetic Moduli of Elliptic Curves}, Annals of Mathematics Studies 108, Princeton Univ. Press, 1985, especially Chapters 2 and 12.
\bibitem{silverman} J. H. Silverman, \emph{The Arithmetic of Elliptic Curves}, second ed., Graduate Texts in Mathematics 106, Springer, 2009, Chapters III--V, especially Theorem V.4.1.
\bibitem{softwareSeries}
S.~Pineda Montoya and V.~Men{\dj}u\v{s}i\'c,
\emph{Computational supplement for six supercongruence papers on Sun's Conjectures 23, 30, 32, 49, 67 and 74},
version 1.0.0, Zenodo (2026).
\href{https://doi.org/10.5281/zenodo.25704917}{doi:10.5281/zenodo.25704917}.
\end{thebibliography}
\end{document}